\documentclass[11pt,letterpaper]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks,pdfauthor={Ian D'Ambrosio},pdftitle={What the median reveals about ancestry in branching Brownian motion with selection}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\V}{\operatorname{Var}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\HH}{\mathcal H}
\newcommand{\calL}{\mathcal L}

\newcommand{\oo}{o_{\Prob}(1)}

\newcommand{\one}{\mathbf 1}

\allowdisplaybreaks
\title[The median and the genealogy of $N$-BBM]{What the median reveals about ancestry in branching Brownian motion with selection}

\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
We study the joint law of front displacement and ancestry in branching
Brownian motion that keeps the $N$ rightmost particles. Brunet, Derrida,
Mueller and Munier predicted how a front jump determines the fraction
of descendants of one family. We ask how much of the genealogy
one can predict from the median alone.
Start with stationary gaps and observe a fixed interval on the
$(\log N)^3$ time scale. The centered median and the ancestral partitions
of a fixed uniform terminal sample converge jointly in finite-dimensional
distributions. At each jump of height $y$ of the limiting median, mark
each current ancestral block independently with probability $1-e^{-y}$.
Reading backwards, merge the marked blocks. This gives the
Bolthausen--Sznitman coalescent at time $\pi^2 t$ for elapsed backward time $t$.
For any fixed finite set of times, the median path alone predicts the
partition vector as well as the entire unnamed ranked history and sampled ranks.
The expected total variation distance between the two conditional laws
tends to zero.
\end{abstract}
\maketitle

\section{Two observations of the same population}
Suppose the limiting front jumps forward by $\log 2$. If two lineages
reach this jump going backwards, each joins the same family with
probability $1/2$, independently of the other. They therefore merge
at this jump with probability $1/4$. The jump reveals the chance of
a merger, not its outcome.

Brunet, Derrida, Mueller and Munier predicted this relation in
\cite[arXiv v1, (89)]{bdgene}. Brunet and Derrida used it for speed bias \cite{bias}.
Brunet, Derrida, Mueller and Munier also predicted the logarithmic
correction to the speed and the leading variance and higher cumulant
rates \cite{bdphys}. In our units the predicted front shift $y$ gives
the family fraction $1-e^{-y}$. Berestycki, Berestycki and Schweinsberg
\cite[pp.~7--8]{bbs} credit Bertoin and Le Gall \cite{blg} with identifying
the Bolthausen--Sznitman genealogy of Neveu's branching process.
Here we must identify the mergers from particle positions.
Theorem~\ref{joint} proves the joint rule for the selected Brownian system. Its proof follows
inherited colours and the front position in the same population.
An event that increases the total weighted mass from $z$ to $(1+r)z$
adds $rz$ to one colour. The logarithm of the total mass gives the
displacement $\log(1+r)$. The added fraction of the new mass is
$r/(1+r)$. These are two observations of one event in the limit.

Theorem~\ref{posterior} asks whether observing every ranked path
reveals more. This does not follow from joint convergence. For example,
a vanishing perturbation of a measurement can encode a binary choice
in its last recorded digit. We must control what the observer can infer
before taking the limit. We first bound the effect of disclosing the
sampled ranks. We then approximate the conditional law by a rule that
uses only median increments on a deterministic grid.

\paragraph{Independent and concurrent work.}
On 22 December 2026 Blake Stone \cite{stonegene} claimed convergence of
the finite-dimensional laws of the sampled partitions to those of the
Bolthausen--Sznitman coalescent. His result allows a deterministic
initial wait of order $(\log N)^2\log\log N$ and is uniform over
deterministic starts. He also claims convergence of moments of the
time to a common ancestor for a fixed sample in equilibrium.
His genealogy argument also uses the same rare families, with the same
intensity and marking fraction after conversion of units.
In the companion file \cite[(8.1)]{stonetail} he claims
an exponential tail for the time to a
common ancestor of a uniform pair. This differs from conditioning
on the ranked paths and allowing the observer to choose the ranks.
The stationary addendum \cite{stonefront} claims joint $W_1$ convergence
of finite vectors of centered log-mass, quantile and minimum increments.
It also gives static shape offsets in every fixed $L^p$, $p>0$.
For arbitrary starts after an initial wait it gives weak convergence
of the log-mass increments.
Stone's separate result \cite{stonestart} also concerns nonstationary starts.
For each fixed quantile, he claims convergence at finitely many positive
times to Maillard's process plus a quantile offset, after removing the
linear motion and an initial shift. He states this uniformly for his
broad Good deterministic configurations and reports an extension to
arbitrary deterministic starts after burn-in, with the shift measured then.
On 26 December 2026 Qian Peng and Peiwei Wu posted a manuscript
on the genealogy limit \cite{pengwu}. Their Theorems A and B cover
finite-dimensional partition laws for a fixed uniform sample after
an initial wait from coincident positions. They also give a short-time
second-moment measure for family sizes and a Poisson marking construction
for the partitions. In our time units both
groups obtain the clock $\pi^2 t$.
The author describes the original work on the overlapping results as
independent and concurrent. The dates alone do not establish independence.
The private draft PDF records a creation time of 26 December 2026 at 14:20 UTC.
Peng and Wu's initial deposit dates to 17:28 UTC that day.
We substantially revised the proofs after reading both groups' work.
We claim no priority for any overlapping result, including the genealogy
limit, marking mechanism, displacement marginal and third-order speed.
Even the two marginal laws together do not specify how the median and
ancestry depend on one another or what the rest of the ranked history adds.
We found neither joint assertion in the manuscripts by Stone and by
Peng and Wu (through version 2.3.0) that we examined.
Our literature search was incomplete.

B\'erard and Gou\'er\'e \cite{bg} proved the leading speed correction for
a related branching walk with selection. For $N$-BBM from deterministic
positions, Groisman and Soprano-Loto \cite[Theorem~1.1(1)]{gs}
proved that the maximum divided by time converges almost surely and in
$L^1$ to a deterministic speed. As $N$ grows, this speed tends to
$\sqrt{2}$ in their units, or $1$ in ours. Stone
\cite{stonespeed} states the expansion through the constant term at order
$(\log N)^{-3}$, using a companion discrete theorem. In our units his
constant is $\pi^2(\gamma_S-\log(2\pi^2))$, where
\[
 \gamma_S=\lim_{s\downarrow0}\left(s^{-1}\mathbb E\log(1+sD)-\log(1/s)\right),
 \qquad D=\lim_{t\to\infty}\sum_u(-X_u(t))e^{X_u(t)}.
\]
Here $X_u(t)=\sqrt2\,y_u(t)-2t$ for unrestricted rate-one branching
Brownian motion from zero. Our expression uses $\gamma+\log A$ from
\eqref{cons} in place of $\gamma_S$. We have not independently checked
the identity between these definitions.

Wu and Peng \cite{wupeng} obtain $2\pi^2 j!\zeta(j)$ for the long-time
cumulant rate of order $j\ge2$ of the signed mass of the stochastic
Fisher--KPP front after multiplication by $(\log N)^3$ and passage to the limit.
The analogous question in
Theorem~\ref{transport} concerns a different dynamics. Each birth removes
the leftmost particle, so the population stays exactly $N$.

\section{Model and results}

Each of $N$ particles performs independent standard Brownian motion, splits
into two at rate $1/2$, and passes its labels to both children. At each split
delete the leftmost of the resulting $N+1$ particles. Which duplicate is
deleted in a tie is immaterial. Write $Q_N$ for the median (either fixed
middle rank), and set
\[
 h=\log N,\quad L=h+3\log h,\quad k=\pi/L,\quad
 \mu=(1-k^2)^{1/2},\quad S=L^3 .
\]
All large-$N$ formulas concern sufficiently large $N$. Write $w_L$ for the
survival probability at distance $x$ from killing at zero of ordinary
branching Brownian motion with drift $-\mu$ and the same splitting rule. Put
\begin{equation}\label{cons}
 A=\lim_{L\to\infty}e^{\mu L}w_L'(0),\qquad C_*=\frac{A}{2\pi^2},\qquad
 v_*=\pi^2(\gamma+\log C_*),
\end{equation}
where $\gamma$ is Euler's constant. The positive finite limit follows from
the survival theorem of Berestycki, Berestycki and Schweinsberg
\cite{surv}. This specifies the additive constant without a choice of
origin for a critical wave.

\begin{theorem}[The joint limit]\label{joint}
Start the gaps in their invariant law, or start from any configurations,
possibly random, and wait a deterministic time $a_N$ with
$a_N/L^{5/2}\to\infty$. One can take $a_N=0$ both in the invariant case and
for independent initial positions with density proportional to
$e^{-x}\sin(kx)$ on $(0,L)$.
On any fixed interval $[0,T]$ the finite-dimensional distributions of
\[
 Q_N(a_N+St)-Q_N(a_N)-\mu St
\]
converge to those of a L\'evy process $Y$ starting at zero, of mean
$v_*t$, with no Gaussian part and jump intensity
\begin{equation}\label{jump}
 \pi^2\dd t\,\frac{ \dd r}{r^2},\qquad y=\log(1+r),\qquad 0<r<\infty .
\end{equation}
At time $a_N+ST$ sample any fixed number of different particles uniformly.
Jointly, the partitions by common ancestor at earlier observation times
converge to the following backward process. Conditional on the jumps,
independently mark each current block at each jump with probability
$r/(1+r)$ and merge the marked blocks. Marks use fresh randomness.
Thus a specified set of $j\ge2$ among $b$ blocks merges at rate
\[
 \pi^2\int_0^1 p^{j-2}(1-p)^{b-j}\dd p
 =\pi^2\frac{(j-2)!(b-j)!}{(b-1)!}.
\]
These are the Bolthausen--Sznitman rates with clock $\pi^2t$.
The genealogy alone holds back to time zero also when all particles start
at the same point, sampled at $ST$ with $T>0$.
\end{theorem}

The joint statement includes multiple observation times on either side of
any sample partition. For the partitions it also gives convergence of the
vector of all pairwise merger times censored at the horizon, by evaluating
their joint survival functions. On the fixed $S$ scale the asserted convergence to the jump process is only finite-dimensional.

\begin{theorem}[What the median reveals]\label{posterior}
Take the joint regime of Theorem \ref{joint} on $[0,T]$, $T>0$.
Use a uniform ordered sample of fixed size without replacement at $T$.
Let $G$ be its vector of ancestor partitions at finitely many fixed
times. The observer knows the sampled ranks $J$ and the entire ranked
history $\HH$, including the times and ranks of every split, but no
names. Let $M_N$ denote just the centered median process in
Theorem \ref{joint}. Then
\begin{equation}\label{suff}
 \E\left\|\calL(G\mid\HH,J)-\calL(G\mid M_N)\right\|_{\rm TV}
 \longrightarrow 0 .
\end{equation}
Here $\calL(\cdot\mid\cdot)$ denotes conditional law. There is an
explicit approximation using only a grid of median measurements.
Take any deterministic subdivisions containing all observation times
and the endpoints, with mesh $a\downarrow0$. Work backwards over the
intervals. For each forward increment $y$ of $M_N$,
apply the independent mark rule of Theorem \ref{joint} with
probability $1-e^{-y}$ if $y>\eta$, doing nothing otherwise.
Write $D_{a,\eta}$ for the resulting distribution of $G$. Then
\begin{equation}\label{decoder}
 \lim_{\eta\downarrow0}\limsup_{a\downarrow0}\limsup_{N\to\infty}
 \E\left\|\calL(G\mid\HH,J)-D_{a,\eta}\right\|_{\rm TV}=0 .
\end{equation}
The posterior probability that two lines are still distinct at time
zero therefore converges in distribution to
\[
     \prod_{0<t\le T}\big[1-(1-e^{-\Delta Y_t})^2\big].
\]
\end{theorem}

For example, the last random variable has first two moments
$e^{-\pi^2 T}$ and $e^{-5\pi^2 T/3}$ by the Poisson formula.
It lies strictly between zero and one almost surely, since the sum
of squared marking probabilities is finite and positive. Thus a full
record of all ranked motions leaves genuine uncertainty, and the
median retains the predictive information about this sample tree.
This goes beyond convergence in joint distribution. An arbitrarily
small feature of a measured path could in principle encode the entire
tree without altering that convergence.

\begin{theorem}[Infinite-time transport]\label{transport}
For each fixed $N$ from deterministic initial data, let
\[
 v_N=\lim_{u\to\infty}u^{-1}\E Q_N(u),\qquad
 D_N=\lim_{u\to\infty}u^{-1}\V Q_N(u).
\]
Both limits exist and are independent of the configuration. The speed
also holds almost surely. As $N\to\infty$,
\[
 v_N=\mu+\frac{v_*}{L^3}+o(L^{-3}),\qquad
 D_N=\frac{\pi^4}{3 L^3}+o(L^{-3}).
\]
More generally, for every fixed integer $n\ge2$, the cumulant
rate exists and satisfies
\[
 \lim_{u\to\infty}\frac{\kappa_n(Q_N(u))}{u}
       =\frac{ \pi^2 n!\,\zeta(n)+o(1)}{L^3}.
\]
These assertions hold for any rank at fixed $N$. In addition, in gap
equilibrium, for every sequence of integers $m_N\to\infty$,
\[
 \frac{Q_N(m_N S t)-Q_N(0)-v_N m_N S t}{\sqrt{m_N}}
 \quad\Longrightarrow\quad \frac{\pi^2}{\sqrt3}\,W(t)
\]
in finite-dimensional laws, with $W$ standard Brownian motion.
For the translation coordinate $B$ defined below, taken in the
laboratory frame, this convergence holds as processes on compact
time intervals in the Skorokhod $J_1$ topology.
\end{theorem}

A direct test of both theorems is a relation between measurements at
opposite time scales. In the invariant gap process let $T_2$ be the
time back to the common ancestor of two uniformly sampled particles.
We prove $D_N\E T_2\to\pi^2/3$ in Section \ref{pair}, including the
tail estimate needed to pass to the mean.

The Brownian selection conjecture originates in the noisy front and
genealogy predictions of Brunet, Derrida, Mueller and Munier
\cite{bdphys,bdgene}. Berestycki, Berestycki and Schweinsberg
\cite{bbs} proved the coalescent limit with a prescribed absorbing wall and
fluctuating population. Maillard \cite[Theorem 1.1]{maillard} starts, in our binary case,
with independent positions of density proportional to $e^{-x}\sin(kx)$ on $(0,L)$.
For each fixed quantile he proved finite-dimensional convergence after
subtracting the linear motion at speed $\mu$ on the $h^3$ time scale.
The limit is a L\'evy process plus the initial limiting quantile.
His comparison changes the
genealogical tree. The order of limits for $D_N$ is a second issue,
since finite-time weak convergence does not bound accumulated correlations.
Theorem \ref{speedcond} below also gives the coalescents predicted
by Brunet and Derrida \cite{bias} for speed bias, by conditioning
on an interval of displacements in the large-population limit.
Our results concern the fixed-size Brownian model itself. They do not
assert a theorem for discrete-generation random walks with arbitrary jump
laws.

\paragraph{Plan.}
Give each family a colour. Test each colour with a different translate
of the same survival function. Motion and branching then cancel in
the drift of the product over particles. Only deletion remains.
We need the colour of the leftmost particle only after averaging in
time. Near the left edge the population constraint fixes the intercept
of a linear profile whose slope comes from the first sine mode.
This determines the average deletion term. In Section \ref{marked}
we invert the resulting equation. A single jump both moves the front
and gives one family a positive fraction of the population.

Section \ref{memory} asks how the terminal rank affects the law of
an ancestor when we know the ranked paths. Section \ref{postproof}
uses the loss of this dependence to compare two assignments of names
to the same paths. The median records the sizes of the large jumps.
The comparison tells us what uncertainty remains about the mergers.

The same loss of dependence controls long-time fluctuations. Moving
one initial particle changes a future rank through its descendants.
For an increment we subtract the responses at two times. Their
difference decays fast enough to sum the correlations that enter
each cumulant rate. Finally, Section \ref{conditioned} returns to
the limiting jump process and conditions on the displacement.
\section{The front coordinate and the survival product}\label{products}

Work in the frame moving at $\mu$. Write $u$ for physical time,
$t=u/S$ for scaled time, $X_j$ for positions and $m$ for their minimum.
For any nonempty finite cloud define $B$ by
\[
 q(x)=e^{\mu(x-L)}\left(2+\frac{\sin(k[x]_0^L)}k\right),
 \qquad \sum_j q(X_j-B)=1,
\]
where $[x]_0^L$ clips $x$ to $[0,L]$. The logarithmic derivative
of $q$ lies between $1/3$ and $2$ away from the corners for large $L$.
Indeed its distance from $\mu$ is at most $1/2$. Thus the equation
has a unique solution. Monotonicity in each position and translation
covariance imply the Lipschitz bound with constant one for the maximum
norm. Since $q(L)=2$ and $Nq(4\log L)>1$, for $N$ particles
\begin{equation}\label{bm}
 X_{\max}\le L+B,\qquad m\le B+4\log L .
\end{equation}

\subsection{Fixing the wave translation}
For $x\ge0$ let $w_L(x)$ be the survival probability from one particle
at $x$, with drift $-\mu$, binary splitting at rate $1/2$, absorption
at zero and no selection. It solves
\[
 w''-2\mu w'+w-w^2=0,\qquad w(0)=0,\quad w(+\infty)=1.
\]
The process at time $2t$ divided in space by $\sqrt2$ has rate one,
standard Brownian variance and drift $-\sqrt2\mu$. Thus in
\cite[Theorems 1 and 3]{surv} the distance parameter is $L/\sqrt2$
and $2-2\mu^2=2\pi^2/L^2$. In particular $w_L(L+s)$ converges to
their limiting wave at $s/\sqrt2$, with no free translation. The
convergence is locally uniform by monotonicity and continuity of the
limit. With $C_{\rm surv}$ the coefficient in their Theorem 3,
\begin{equation}\label{wave}
 w_L(x)\sim A e^{\mu(x-L)}\frac{\sin(kx)}k,
 \qquad A=\pi C_{\rm surv}/\sqrt2,\quad x>0,\quad L-x\to\infty .
\end{equation}

We need the equation even for negative arguments. Put
$g(x)=e^{-\mu x}w_L(x)$ and $d=w_L'(0)$. Then
\[
 g(x)=d\frac{\sin(kx)}k+
 \int_0^x\frac{\sin(k(x-s))}k e^{\mu s}g(s)^2\dd s .
\]
At $x=1$ the integral is $O(e^{-2\mu L})$ by monotonicity of $w_L$
and \eqref{wave}. Hence $e^{\mu L}d\to A$. On a negative interval
$[-a,0]$ let $M$ denote the supremum of $|g(x)|/(1+|x|)$.
The integral divided by $1+|x|$ is bounded by
$M^2\int_{-\infty}^0 e^{\mu s}(1+|s|)^2\dd s\le C M^2$.
Since $M\le d+C M^2$ and $M$ starts at zero, continuity gives
$M\le2d$ for all large $L$. Differentiating the formula also bounds
$|g'|$ by $d+CM^2$. Thus the continuation exists on the entire
negative half-line and satisfies
\[
 |w_L(x)|\le Ce^{\mu(x-L)}(1+|x|)\quad(x\le0),\qquad
 e^{\mu L}w_L(x)\to A x e^x\quad\text{locally on }\mathbb R .
\]
For the positive part of each compact interval use the same integral
formula and monotonicity at its right endpoint.

On $[1,L]$ we have $w_L\asymp q$. Indeed along any sequence either
the distance to $L$ has a bounded subsequence, where tip convergence
applies, or it tends to infinity, where \eqref{wave} applies.
On $[0,1]$ use monotonicity at one to obtain $w_L\le Cq$.
For $s\ge0$ we also have $1-w_L(L+s)\le e^{-cs}$ for small fixed
$c>0$. The operator $\partial_s^2-2\mu\partial_s-w_L(L+s)$ annihilates
the deficit and sends the exponential to a negative function since
$\inf_{L\text{ large}}w_L(L)>0$. Apply the maximum principle at a
putative positive maximum of their difference, using decay at infinity.

\subsection{The effect of deletion}
For inherited colours $i(j)$ and fixed translates $b_i$ write
$f_j=1-w_L(X_j-b_{i(j)})$ and $F_{\mathbf b}=\prod_j f_j$.
The survival equation cancels the drift from branching and motion.
Only deletion remains. With $I$ the colour at the minimum, the
scaled drift is
\begin{equation}\label{dr}
 G_{\mathbf b}=\frac{NS}2 F_{\mathbf b}
 \left(N^{-1}\sum_j f_j\right)\frac{w_L(m-b_I)}{1-w_L(m-b_I)} .
\end{equation}
For the martingale part $M_{\mathbf b}$ we have, uniformly over
starting states and fixed choices of translates,
\begin{equation}\label{ui}
 \E\left(\int_0^T |G_{\mathbf b}|\dd t\right)^2+
 \E[M_{\mathbf b}]_T\le C_T .
\end{equation}
For a common translate $b$ write $F_b$. This product detects the
location of the front: for $R\ge1$,
\begin{equation}\label{levels}
 B\le b-R\implies F_b\ge1-Ce^{-R/3},\qquad
 B\ge b+R\implies F_b\le Ce^{-cR} .
\end{equation}

We record the product bounds used at entry. Put $f=1-w_L$. Its equation
is $f''-2\mu f'+f^2-f=0$. In the product, motion cancels splitting
before deletion. A split of particle $j$ gives the extra factor
$F_{\mathbf b}f_j(1/f_{\min}-1)$ from deletion. The minimum refers to
position, not to the smallest factor. This formula also covers a split
at the minimum. Pairwise ties have zero physical duration between
successive splits, and independent split clocks avoid them almost surely.
Summing at rate $S/2$ gives \eqref{dr}. The negative continuation gives
$0<f\le1+Ce^{-\mu L}$, so the product, and each product with one
factor removed, is at most 2 for large $N$. Cancellation of $f_{\min}$
therefore gives $|G|\le CNS$ for each fixed $N$. The local martingale
is a true martingale on each fixed interval. On $\{G<0\}$ the extra
factor $|w_L(m-b_I)|\le Ce^{-\mu L}$ gives $G\ge-C$.

For $V_s=\int_s^T|G|\dd t$, the product bound and the negative drift
bound give $\E[V_s\mid\mathcal F_s]\le D=2+2CT$. The identity
$V_s^n=n\int_s^T|G_t|V_t^{n-1}\dd t$, conditional Fubini, and induction
give $\E[V_s^n\mid\mathcal F_s]\le n!D^n$. For a martingale starting
at zero, the product identity then gives
$\E[M]_T=\E M_T^2\le8+4D^2$. These estimates hold for each fixed
translate vector and starting state. They do not bound a supremum over
translate vectors.

For a common translate $b$ let $y_j=X_j-b$ and $Q=\sum_jq(y_j)$.
The logarithmic derivative bounds for $q$ give
$Q\le e^{-R/3}$ when $B\le b-R$ and $Q\ge e^{R/3}$ when
$B\ge b+R$. In the first case the terms with $y_j\ge0$ contribute
at most $CQ$ to the sum of positive wave values by strip comparison
and the bound $w_L\le1$ beyond the strip. For $y_j<0$ put
$D=b-B$ and $z_j=X_j-B$. The continuation bound gives
\[
 |w_L(y_j)|\le C e^{\mu(y_j/2-L)}
 \le C e^{-\mu D/2}\bigl(e^{-\mu L}+q(z_j)\bigr).
\]
Indeed $e^{\mu z_j/2}\le 1+e^{\mu z_j}$. Since $\sum_j q(z_j)=1$
and $Ne^{-\mu L}=O(L^{-3})$, these terms cost at most $Ce^{-R/3}$.
Drop factors above one to obtain $F_b\ge1-Ce^{-R/3}$.
In the second case, if some
$y_j\ge L+R/6$, the tip deficit gives $F_b\le2Ce^{-cR/6}$.
Otherwise $w_L\ge ce^{-R/6}q$ on $[1,L+R/6]$, by strip comparison
up to $L$ and monotonicity beyond it. The terms below 1 contribute
at most $Nq(1)=O(L^{-3})$ to $Q$. Thus
$F_b\le2\exp(-ce^{R/6})$. This proves \eqref{levels}.
When $|B-b|\le1$, $Q\in[e^{-2},e^2]$ and all $y_j\le L+1$.
The same comparison gives $\sum_j(w_L(y_j))_+\ge c$. The product of
factors above one is $\exp(O(L^{-3}))$, so $F_b$ stays below one by a
fixed amount. Tip convergence also gives $f\ge c'>0$ on this range,
and the negative arguments contribute at most $CNe^{-\mu L}$ to
the absolute wave sum. Thus $-\log F_b\le C(Q+L^{-3})/c'$ and
$F_b$ stays above zero by a fixed amount.

\begin{lemma}[Upward excursions]\label{up}
From $B(0)=0$, for fixed $T$ and $1\le a\le L/10$,
\[
 \Prob\{\sup_{u\le TS}B(u)\ge a\}\le C_T e^{-c_T a} .
\]
\end{lemma}
\begin{proof}
Put $J=L+a+5$ and take a smooth cutoff $0\le\chi\le1$ equal to
one above zero and zero below $-1$. Sum the weights
\[
 h_a(x)=\chi(x)e^{\mu(x-L)}\frac J\pi\sin\frac{\pi(x+2)}J
\]
and stop at the first crossing of $a$ by $B$. Before stopping,
$x\le L+a$ by \eqref{bm}. The weights are nonnegative, so deletion
only decreases the sum. On $x\ge0$ the motion and splitting operator
$\tfrac12\partial_x^2-\mu\partial_x+\tfrac12$ multiplies the weight
by $\tfrac12\pi^2(L^{-2}-J^{-2})\le C(a+1)/S$. On the cutoff interval
each error is at most $Ce^{-\mu L}$. The sum of these errors is at
most $C/S$.

On $[0,L+a]$ the sine factor including $J/\pi$ is comparable to
$\min(x+2,L+a+3-x)$. Thus initially $h_a(x)\le C(a+1)q(x)$ for
$x\le L$, also on the cutoff interval. At crossing all positions
still satisfy $x\le L+a$, since a split does not increase the maximum.
For $x\ge0$ in this range the same minimum dominates a constant times
$2+\sin(k[x-a]_0^L)/k$. Hence $h_a(x)\ge c e^{\mu a}q(x-a)$ there.
The sum of $q(x-a)$ at crossing is at least one even with overshoot,
and negative positions contribute at most $Nq(0)=O(L^{-3})$.

Gronwall's inequality bounds the expected stopped sum by
$C(a+1)e^{C(a+1)t}$ for scaled $t\le1$. Comparison at crossing gives
the required bound for a small absolute time $t_0>0$. Divide $[0,T]$
into $n$ intervals of length at most $t_0$. A crossing requires an
increase of at least $a/n$ from some interval's left endpoint within
that interval. Recenter there and sum the conditional bounds, using
the trivial bound one for $a<n$.
\end{proof}

\section{The lower edge and downward excursions}

For any colour, or for the whole population, define the tilted tail and
measure using the original population size $N$:
\[
 U(x)=N^{-1}e^{\mu x}\#\{j:X_j>x\},\qquad
 \nu=N^{-1}\sum_j e^{\mu X_j}\delta_{X_j}=\mu U-\partial_x U.
\]
In physical time, in the sense of distributions,
\begin{equation}\label{tail}
 dU=\left(\tfrac12 U''+\tfrac12 k^2 U
 -\tfrac12 e^{\mu x}\one_{\{m>x\}}\one_{\{I\ {\rm in\ colour}\}}\right)\dd u+dM.
\end{equation}
To obtain this identity, test against $\phi$, apply It\^o's formula to
$\int_{-\infty}^{X_j}e^{\mu x}\phi(x)\dd x$, and subtract the tail of
the deleted particle. At a split of the minimum, the deleted copy has
the same position and colour as the pre-split minimum.

Call a state regular with constant $R$ if, recentered at $B$,
$U(x)\le R(1+x)$ for $0\le x\le L/4$. We allow fixed changes in the
regularity constant.

\begin{lemma}[Smoothing]\label{smooth}
Suppose $\sup B\le a$, where $0\le a\le L/20$, on a physical interval
starting at zero of length at most $TS$. Except on an event of probability
$O_T(e^{-cL})$,
\[
 U_u(x)\le C e^{\mu a}(1+x)\qquad
 (0\le x\le L/3,\quad u\ge 3L^2).
\]
From a regular start with $B(0)=0$, the bound on $[0,L/10]$ holds
from time zero with a constant depending on $R$. In particular, in the
corresponding ranges, $m(u)\le 2a+C$.
\end{lemma}
\begin{proof}
We first shift positions by $a$. The shifted coordinate $B$ is at most
zero and the shifted tail is $e^{-\mu a}U(y+a)$. For a regular start,
this tail is at most $C_R(1+y)$ on $[0,L/5]$. Indeed,
$y+a\le L/4$ there and $e^{-\mu a}(1+a+y)\le C(1+y)$.
We prove the required estimates in this shifted frame. Below $a$ in
the original frame we use $U(x)\le e^{\mu x}$.

Let $\kappa$ be a nonnegative smooth probability density supported in
$(0,1)$, and write $V$ for the convolution of $U$ with $\kappa$ in
the spatial variable. Since the unweighted tail is nonincreasing,
$V(x)\ge e^{-1}U(x)$. Let $M$ be the corresponding integrated
martingale. We stop on crossing level one by $B$. This
does not stop any path under consideration.

For derivatives of orders zero through three, the Brownian coefficient
and each compensated split jump are bounded by $Ce^{\mu x}/N$ per
relevant particle. A particle is relevant only above $x-2$. A deletion
that changes the convolution also has its parent above $x-2$. Thus the
bracket rate is at most
\[
 C e^{\mu x}U(x-2)/N.
\]
Before this stop the weight identity gives
$U(y)\le e^{\mu(L+1)}/(2N)\le CL^3$. Indeed every particle above
$y$ contributes at least $2e^{\mu(y-1-L)}$ to the defining sum.
Doob's inequality, integration over $[-2,0.65L]$, and the unit-interval
bound $\sup |f|^2\le2\int(f^2+(f')^2)$ give, with the stated exception,
\[
 \sup_{u\le TS,\,-2\le x\le0.65L}
 (|M_u(x)|+|M'_u(x)|+|M''_u(x)|)\le\varepsilon,
 \qquad \varepsilon=e^{-cL}.
\]
The tested identity and its spatial derivatives also give smooth
versions of these martingales. For each inherited colour use the same
bound with the \emph{whole} tail on the right. A parent of another
colour can cause a deletion.

Put $W=V-M+\varepsilon$. Then $W\ge0$ and
\[
 \partial_u W\le \tfrac12 W''+\tfrac12 k^2W+C\varepsilon.
\]
For fixed $0<\alpha<\beta<0.65$, the weight identity also gives
\begin{equation}\label{edge-integrals}
 \int_{\alpha L}^{\beta L}W(y)\dd y\le CL^2,\qquad
 \int_0^{L/2}(1+y)W(y)\dd y\le CL^3.
\end{equation}
For the first bound, integrate the contribution of each particle.
The sine factor in $q$ is of order $L$ until the particle reaches
$(1+\beta)L/2$. Beyond that point, the exponential loss absorbs the
factor $L$. For the second bound, split particle positions at $3L/4$.
Below the split, the sine factor supplies the required factor
$1+y$. Above it, exponential loss gives the bound. The added
martingale error is absorbed into the constants.

We next obtain a pointwise bound in the interior. Rescale space by $L$,
time by $L^2$, and $W$ by $L$. On a compact interior interval, the
rescaled spatial integral is bounded by \eqref{edge-integrals}. Multiply
the subsolution by a nonnegative smooth cutoff that equals one near the
observation point. In the Gaussian representation, the cutoff adds
$-\partial_x(\eta'W)+\eta''W/2$. Its support stays away from the
observation point, so the Gaussian and its first derivative are
uniformly bounded there over the preceding rescaled unit of time.
Write the subsolution inequality as an equality with a nonnegative
slack subtracted. The convolution of that slack with the nonnegative
cutoff and Gaussian is nonpositive and can be discarded. The bounded
integral controls the remaining terms. The bounded potential changes
only the constant. Consequently $W(L/2)\le CL$ after time $L^2$.
For a regular start the same argument gives $W(L/6)\le C_RL$ from
time zero: use a cutoff supported in $(0,L/5)$ and use the initial
supremum bound when the elapsed time is less than $L^2$.

On $[0,b]$, with $b=L/2$ or $b=L/6$, we have $W(0)\le C$.
A suitable multiple of $\cos(kx)+L\sin(kx)$ dominates the boundary
values and is at most $C(1+x)$. To absorb the forcing add
\[
 \frac{2C\varepsilon}{k^2}
 \left(\frac{\cos(k(x-b/2))}{\cos(kb/2)}-1\right).
\]
This is nonnegative, solves the stationary forced equation, and is
$O(L^2\varepsilon)$. For regular data, enlarge the multiple to dominate
the initial values on $[0,L/6]$.

For arbitrary data, start the comparison at time $L^2$ on $[0,L/2]$.
The remaining initial contribution has zero boundary values. After a
further time $L^2$, its Dirichlet kernel with potential is at most
$Cxy/L^3$. This follows from the sine series and
$|\sin(n\pi x/b)|\le n\pi x/b$. The second bound in
\eqref{edge-integrals} makes the contribution at most $Cx$.
The parabolic comparison principle proves the shifted estimates.
Shifting back proves the displayed tail bounds. Below the minimum,
$U(x)=e^{\mu x}$. Comparing this with the tail bound at $x=2a+C$
gives the minimum estimate. For the regular case, use the shifted
bound at $y=a+C_R<L/6$ when the corresponding original point lies
outside $[0,L/10]$.
\end{proof}

\paragraph{A shorter wave.}
An upper bound on the minimum lets lines above a fixed level evolve
without selection. A shorter survival wave gives a product that is
small initially and close to one after a large downward excursion.
We smooth its correction near the tip, so no derivative jump is needed.

\begin{lemma}[Downward excursions]\label{down}
For $1\le d\le L/10$, $B(0)=0$ and fixed $T$,
\[
 \Prob\{\inf_{u\le TS}B(u)<-d\}\le C e^{-cd}
\]
from a regular start. From an arbitrary start this holds for
$d\ge C_0\log L$. Constants may depend on $T$ and, in the regular
case, on $R$. In either case the excursion in absolute value has all
fixed moments uniformly bounded in the regular case and
$O((1+\log L)^p)$ for the $p$th moment otherwise.
\end{lemma}
\begin{proof}
It is enough to consider large $d$. Set
\[
 b=-d/2,\quad -1\le K\le d/8+2,\quad J=L+b-K,\quad
 \mu'=\sqrt{1-\pi^2/J^2},\quad \delta=\mu-\mu'.
\]
Then $0<\delta\le Cd/S$. Let $w=w_J$ and choose $z_0$ with
$w(z_0)=1/2$. Choose a smooth nonincreasing $\chi$ that is one on
$(-\infty,0]$, zero on $[1,\infty)$, and takes values in $[0,1]$.
Define, for $z\ge0$,
\[
 \phi(s)=-\int_s^1\chi(t)\dd t,\qquad
 A(z)=(1-D\delta)e^{\delta\phi(z-z_0)},\qquad
 v(K+z)=A(z)w(z).
\]
Choose $D$ large and fixed. For large $L$, $v$ increases from zero and
stays below one. Its residual divided by $v$ is
\[
 \delta\chi'+\delta^2\chi^2-2\mu\delta\chi
 +2\delta(\chi-1)\frac{w'}w+(1-A)w,
\]
where $\chi$ and $\chi'$ are evaluated at $z-z_0$. Below $z_0$ the
residual is at least $-2\delta v$, and $v\le1/2$. Above $z_0$,
$w'/w\le1$ for large $L$. A sufficiently large $D$ therefore makes
the residual nonnegative. Thus
\begin{equation}\label{sub}
 v''-2\mu v'+v-v^2\ge-2\delta v\one_{\{v\le1/2\}}.
\end{equation}
For the derivative bound put $p=w'$. The equation gives
$p'\ge 2\mu'p-1/4$. If $p$ ever exceeded $1/(8\mu')$, comparison
with the solution of the equality would force exponential growth,
contrary to $w\le1$. Thus $w'/w\le1/(4\mu')<1$ above $z_0$.

For free branching killed at $K$, write $P=\prod(1-v)$. Killing at $K$
does not change $P$. By \eqref{sub}, its drift is at most
$2\delta P\log(1/P)$, since $v/(1-v)\le2[-\log(1-v)]$ when
$v\le1/2$. We use the following stopped form of this estimate. For
any stopping time $\tau\le H$,
\begin{equation}\label{os}
 \E P_\tau\le P_0^{\exp(-2\delta H)}.
\end{equation}
To prove it, set $r(u)=e^{2\delta(u-H)}$. The continuous martingale
correction and the split remainder for $P^{r(u)}$ are nonpositive by
concavity. The remaining drift is at most
\[
 P^r\{r'\log P+2\delta r\log(1/P)\}=0.
\]
Stop first at a population cutoff and a positive lower cutoff for $P$.
The finite forest on a compact interval has finitely many births and
bounded paths almost surely, so its product has a positive pathwise
lower bound. Bounded convergence removes the cutoffs. Finally
$P_\tau\le P_\tau^{r(\tau)}$. This also covers extinction, where
$P=1$.

We record the weight comparisons used below. Put $t=L+b=K+J$.
The wave asymptotic \eqref{wave}, tip convergence, and monotonicity
give, for large $d$ uniformly over the stated range of $K$,
\begin{align}
 v(x)&\le Cq(x-b) &&(x\ge K),\label{edge-upper}\\
 v(x)&\ge c e^{d/8}q(x) &&(K+1\le x\le L-d/4),\label{edge-lower}\\
 v(x)&\ge c &&(x\ge L-d/3).\label{edge-high}
\end{align}
For example, on $K\le x\le t-1$ the shorter wave is comparable to
$e^{\mu(x-t)}\min(x-K,t-x)$. The factor $A$ is bounded between
two positive constants because $\delta L=O(L^{-1})$. The two right
endpoint distances in $v(x)$ and $q(x-b)$ agree. For \eqref{edge-lower},
the exponential gain is $e^{\mu d/2}$ and the distance factors cost
at most $C(1+d)$. On $[t-1,L-d/4]$, use $v\ge c$ and the upper
bound on $q$. At a time when $B\le-d$, \eqref{edge-upper} and the
lower logarithmic derivative of $q$ give
\begin{equation}\label{edge-drop}
 \sum_i v(X_i)\le C e^{-d/6}
\end{equation}
for any subpopulation above $K$.

\paragraph{A short interval.}
Let its length be at most $\tau_*S$, where $\tau_*>0$ is fixed below.
First take $K=d/10$ and suppose at least half the initial $q$-mass
lies above $K+1$. Until the minimum exceeds $K$, the descendants that
stay above $K$ are literally present in the selected population.
Continue their killed free trees independently of later selection.
At a downcrossing before the minimum exception, \eqref{edge-drop}
gives $P\ge1-Ce^{-d/6}$.

If no initial particle lies above $L-d/4$, the mass test and
\eqref{edge-lower} give $P_0\le\exp(-ce^{d/8})$. Otherwise choose
one particle above that level and grow its free tree for $d/1000$
physical units. Except with probability $Ce^{-cd}$, all its paths stay
above $L-d/3$ and its terminal count is at least $e^{d/4000}$.
Put $h=d/1000$. Conditional on the free tree, each terminal lineage
follows a Brownian motion with drift $-\mu$. To leave the region it
must have a downward Brownian fluctuation of at least $d/12-h$.
Every earlier particle has a terminal descendant in this free tree.
Reflection and a union bound therefore cost at most
\[
 2\exp\{h/2-(d/12-h)^2/(2h)\}\le 2e^{-d}.
\]
The terminal count has
the geometric law with mean $e^{d/2000}$. During preparation, one
such path prevents a drop because $X_{\max}\le L+B$. At the end,
\eqref{edge-high} gives $P\le\exp(-ce^{d/4000})$.
If the interval ends during preparation, confinement alone suffices.

Otherwise apply \eqref{os} from the prepared configuration, stopping
at the first subsequent time $P\ge1/2$ or at the interval end. Choose
$\tau_*$ so that $2\delta\tau_*S\le d/8000$, also for $K=-1$ below.
The crossing probability is then at most $Ce^{-cd}$. This proves the
short estimate on the event that the minimum exception has not occurred.
The argument uses no conditioning on future selection.

For an arbitrary start with $d\ge C_0\log L$, the upward estimate
and \eqref{bm}, with upper threshold $d/40$, bound the minimum
exception by $Ce^{-cd}$ after increasing $C_0$. If the mass test fails,
the mass below zero is $O(L^{-3})$ and
$Nq(K+1)\le C(1+d)e^{\mu(d/10+1)}L^{-3}$. Hence at least
$M=\lfloor Ne^{-d/4}\rfloor$ particles are nonnegative. Indeed the
mass in $[0,K+1]$ is at least $1/3$, while $M q(K+1)<1/3$ for
large $L$. Compare them with $M$ particles started at zero and killed
at $-1$.

Pair the smaller population with the leading particles of the selected
population in descending order. Share paired Brownian increments and
birth clocks between events, and reassign pairs after events. Keep each
pair fixed through Brownian crossings. Its position gap stays constant,
so sorting both lists again preserves domination at each rank. A paired
birth preserves the order after truncation when the smaller count is
at most $N$. Extra selected births and kills in the smaller population
also preserve it. Fresh increments and clock memorylessness preserve
both laws. For this comparison use $K=-1$ in the shorter wave. The
initial bound is
\[
 -\log P_0\ge c M e^{\mu d/2}/(NS)\ge c e^{d/8}
\]
after increasing $C_0$. At a downcrossing, rank domination and the
increasing majorant in \eqref{edge-upper} give \eqref{edge-drop} for
the smaller population. It remains to bound overflow.

In coordinates $y=x+1$, stop the smaller system on its first hit of
$L$ or when its count reaches $N$. Lower killing occurs at zero. Put
\[
 g(y)=e^{\mu y}\frac{L+2}{\pi}
 \sin\frac{\pi(y+1)}{L+2},\qquad
 \lambda=\frac12\left(\frac{\pi^2}{L^2}-\frac{\pi^2}{(L+2)^2}\right).
\]
On $[0,L]$, $g\ge2/\pi$, $g(1)\le2e$, and
$g(L)\ge2e^{\mu L}/\pi$. The drifted Brownian generator plus the
birth rate sends $g$ to $\lambda g$. Hence
$e^{-\lambda u}\sum g$ is a nonnegative supermartingale up to the
stop. Count the hitting particle before removal. Localization and
Fatou's lemma justify optional stopping. Since $\lambda S$ is bounded
and $e^{\mu L}$ is comparable to $NL^3$,
\[
 \Prob\{\hbox{overflow or upper hit before }TS\}
 \le \frac{C_T M}{\min(N,e^{\mu L})}\le C_Te^{-d/4}.
\]
Before an upper hit, this stopped system agrees with the system killed
only at $-1$. The stopped product estimate proves the short bound in
the failed-mass case as well.

\paragraph{Restarts.}
Divide $[0,TS]$ into a fixed number $n$ of intervals of length at most
$\tau_*S$. For arbitrary starts apply the short estimate at threshold
$d/n$ after recentering. A union bound proves the claim for
$d\ge nC_0\log L$.

For a regular start, choose $R_0>100(1+C_0)$ and positive thresholds
$d_j$ in geometric progression with ratio $R_0$ and sum $d$. It is
enough to consider $d_1$ above a fixed constant. Set $a=d_1/R_0$.
The upward and smoothing estimates exclude an event of probability
$Ce^{-cd_1}$ outside which, in the original frame,
\[
 B\le a,\qquad m\le2a+C_R,\qquad
 U(x)\le C_Re^{\mu a}(1+x)\quad(0\le x\le L/10).
\]
Before any assigned drop, the starting translation $h$ of interval
$j$ satisfies $-d_j/(R_0-1)\le h\le a$. For
$d_j\ge C_0\log L$ use the arbitrary-start short estimate. Otherwise,
throughout the interval,
\[
 m-h\le2a+C_R+d_j/(R_0-1)<d_j/10
\]
for sufficiently large $d_1$.

At its start, bound the relative $q$-mass below $d_j/10+1$ by
partitioning the nonnegative relative positions into unit bins. In
the bin starting at $\ell$, the fraction of particles is at most
$C_Re^{-\mu(\ell+h)+\mu a}(1+a+|h|+\ell)$, using the smoothing bound
at $\ell+h-1$ when this is nonnegative and the population bound
otherwise. The unit offset includes particles at the left endpoint,
even when the initial configuration has ties.
Multiply by $Nq(\ell+1)\le CL^{-3}e^{\mu\ell}(1+\ell)$ and sum.
Negative relative positions contribute at most $Nq(0)=O(L^{-3})$.
Thus the mass below the test level is at most
\[
 C_RL^{-3}e^{\mu(a+d_j/(R_0-1))}(1+a+d_j)^3=o(1).
\]
The exponent is at most $(\log L)/10$ by the choice of $R_0$.
The mass test therefore holds at the start. Apply the short estimate
on the intersection with the future minimum bound, without conditioning
the free trees on that bound. A union bound costs $Ce^{-cd_1}$.
If all intervals succeed, their total drop is at most $d$.

Finally, the free forest maximum has a polynomial moment bound over
$[0,TS]$, by Gaussian reflection and the first moment $Ne^{TS/2}$.
For a lower bound, follow an initial leader and switch to a surviving
particle at deletion. Each switch has nonnegative position gain, and
the Brownian part has bracket $u$. The initial leader lies between
zero and $L$ up to an additive constant, and
$X_{\max}-L\le B\le X_{\max}+O(1)$. These estimates give polynomial
moments of both excursions. Cauchy--Schwarz at $L/10$ makes the excess
moment contribution negligible. Integrating the exponential bounds
below $L/10$ gives the stated moment estimates.
\end{proof}

\section{From the tip to the population}\label{profile}

For each colour put
\[
 Z_i=\frac{2\pi}{L^2}\int_0^L\sin(kx)\nu_i(\dd x),\quad
 Z=\sum_i Z_i,\qquad H_N=\frac{1}{L^3}\int_{\R}\nu(\dd x).
\]
Here $H_N$ includes all colours. When $B$ is bounded and $H_N=o(1)$,
for fixed translates,
\begin{equation}\label{convert}
 B=\log(Z/(2\pi^2))+o(1),\qquad
 F_{\mathbf b}=\exp(-\textstyle\sum_i C_*e^{-b_i}Z_i)+o(1).
\end{equation}
Indeed $H_N=o(1)$ forces $L-X_{\max}\to\infty$. A fixed shift of the
clipped sine divided by $k$ costs $O(1)$ inside the weight. Terms below
any fixed cutoff cost $O(L^{-3})$ for both the sine weight and the wave.
Apply \eqref{wave} to the remaining terms and expand the logarithm.
The largest individual wave value tends to zero. Finally use
$NL^3e^{-\mu L}\to1$.

\subsection{Heat estimates}
Fix $H>1$ and $T<\infty$ before taking $N$ large. Stop at $B>H$.
Put $\ell=L+H+4$, $D=(0,\ell)$, and
$P_s=e^{k^2s/2}p_s^D$. Let $0\le\chi\le1$ be smooth, zero below $1/4$ and one
above 1. The dynamics of $\langle\nu_i,\chi\phi\rangle$ have linear term
$\langle\nu_i,\chi(\phi''+k^2\phi)/2\rangle$, error
$\langle\nu_i,\chi'\phi'+\chi''\phi/2\rangle$, and deletion drift
$-e^{\mu m}\chi(m)\phi(m)\one_{\{I=i\}}/2$.
For a time-dependent test add its time derivative. The physical bracket
rate before stopping is bounded by
\begin{equation}\label{brack}
 \frac{C}{N}\int e^{\mu y}(|\chi\phi|^2+|((\chi\phi)'+\mu\chi\phi)|^2)
 \dd\nu(y)+\frac{C}{N}e^{2\mu m}|\chi(m)\phi(m)|^2 .
\end{equation}
This follows by squaring the Brownian, birth, and deletion changes.
In particular the integrand is bounded by a constant times
$e^{\mu y}(|\chi\phi|^2+|(\chi\phi)'|^2)$.

Write $d(x)=\min(x,\ell-x)$. For $L^2\le s\le TS$, the sine expansion
gives
\[
 P_s(y,x)\le C_{H,T}d(y)d(x)L^{-3}.
\]
For a derivative in either variable replace its distance factor by 1.
Indeed factor out the first exponential, which is at most
$\exp(C_Hs/L^3)$. The remaining series is dominated by
$C\sum_{n\ge1}n^2e^{-c(n^2-1)}$, using
$|\sin(n\pi y/\ell)|\le n\pi d(y)/\ell$.
For $0<s\le L^2$, the reflected Gaussian series gives
\begin{equation}\label{gauss}
 P_s(y,x)\le Cs^{-1/2}e^{-(x-y)^2/(Cs)}
 (1\wedge d(x)/\sqrt s)(1\wedge d(y)/\sqrt s).
\end{equation}
For a derivative in $y$, replace the last factor by $s^{-1/2}$.
The corresponding first and mixed derivatives are bounded by the
Gaussian with a factor $Cs^{-j/2}$ for $j$ derivatives. To see this,
absorb the derivative polynomial into a wider Gaussian. Image distances
dominate $|x-y|$ and increase by $2\ell$ along four rays. Half the
exponent sums uniformly for $s\le L^2$. Integrating from the nearest
boundary over distance at most $\sqrt s$ supplies each distance factor,
again with a wider Gaussian. The tilt $e^{k^2s/2}$ is bounded here.

The initial distance integral is controlled uniformly after a restart
with $B\le H$, even with arbitrary gaps. Monotonicity gives
$\sum_jq(X_j-H)\le1$, and the logarithmic derivative bound gives
$\sum_jq(X_j)\le e^{2H}$. For $y\le L$,
$d(y)\le H+4+\min(y,L-y)$, and for $y>L$, $d(y)\le H+4$.
The clipped sine and its constant term therefore give
\[
 \int\chi(y)d(y)\nu_0(\dd y)\le C_HL^3.
\]

Let $\E^\circ$ denote expectation with the indicator of survival before
the stop. Uniformly for $L^2\le u\le TS$ and $1\le x<\ell$,
\begin{equation}\label{mean}
 \E^\circ\nu_u([x,x+1])\le C_{H,T}(1+d(x)),\qquad
 \E^\circ H_N(u)\le C_{H,T}/L.
\end{equation}
The first estimate concerns only the occupied part of the interval.
Ignore intervals strictly above $L+H$. For the rest choose a smooth bump
equal to one on $[x,x+1]$ and supported within distance $1/2$ of it,
with its restriction inside the strip. Propagate it backwards with $P$.
Before the upper stop all particles lie below $\ell-3$. Extend the test
smoothly outside that region. At the stop subtract the entire terminal
value of the stopped process, not its left limit. This is a nonnegative
loss even at a birth, since the maximum does not jump up. The stopped
stochastic integral includes the birth jump and has zero mean. Additional
earlier stops are allowed. Drop the nonpositive deletion term.

The initial contribution is $O(1+d(x))$ by the distance integral and the
long-time kernel. At the lower cutoff the tilted mass is bounded by the
population size after normalization. For $1\le s\le L^2$ and $x>4$,
use the mixed derivative from the boundary when the target coordinate
is at most $\sqrt s$. Otherwise use the first derivative directly, since
$s^{-1}\le z s^{-3/2}$ for $z>\sqrt s$. Integrate in the cutoff
coordinate from zero for the kernel itself. This gives a time integral
bounded by
\[
 C\int_0^\infty(1+x)s^{-3/2}e^{-cx^2/s}\dd s\le C.
\]
For $s<1$ and $x>4$ the Gaussian distance bound suffices. For $x\le4$
use the odd periodic extension of the smooth bump for $s\le1$. For
$1\le s\le L^2$ use the mixed derivative, integrating from the boundary for the
kernel. The part after $L^2$ costs $C(1+d(x))$ by the first-mode bound.
Below 1 the total tilted measure is bounded. Summation gives the bound
on $H_N$. For predictable integration replace the strict survival
indicator by the pre-stop indicator almost everywhere in physical time.
This follows from Fubini and does not condition on survival.

\begin{lemma}[Entry]\label{entry}
From any starting configuration there is a time $u_N\le L^{5/2}$,
chosen independently of the evolution, at which the state recentered
at its own $B$ is regular with one universal constant and has
$H_N=o(1)$, except with probability $O(L^{-c})$. The time may be
uniform on a finite deterministic list.
\end{lemma}
\begin{proof}
Recenter initially at zero. By Lemmas \ref{up} and \ref{down}, throughout
the interval to $L^{5/2}$, $|B|\le C\log L$ except with probability
$O(L^{-2})$. Put $J=\lfloor\sqrt L/5\rfloor$ and choose $I$ uniformly
from $1,\ldots,J$, independently of the process. Use the window
$[5(I-1)L^2,5IL^2]$ and set $u_N=5IL^2$. For each integer
$b$ in the preceding range enlarged by two, the expected number of
windows where $F_b$ oscillates by more than a fixed $\eta$ is $O_\eta(1)$.
Variation above $\eta/2$ costs at most $2/\eta$ times total variation.
For the martingale, an oscillation above $\eta/2$ requires an increment
from the left endpoint above $\eta/4$. Sum Doob's bounds over disjoint
increments and use \eqref{ui}.

Choose $\eta$ to be half the fixed product gap at the start. Except with
additional probability $O(\log L/\sqrt L)$, the nearest integer $b$ to
the starting value of $B$ keeps $F_b$ away from both endpoints throughout
the chosen window. The level bounds then give $|B-b|\le A$ there for a
fixed $A$. Condition on the window index and on the past at its start,
not on this last event. Restart in the $b$ frame with upper stop $A+1$.
Write $\tau$ for the elapsed time to this stop. In the new frame,
conditionally on the index and that past, \eqref{mean} gives
\[
 \Prob\{\tau>5L^2,\ H_N(5L^2)>L^{-1/3}\}
 \le L^{1/3}\E^\circ H_N(5L^2)\le C_A L^{-2/3}.
\]
The bound holds for every starting state in this frame with
$|B(0)|\le1/2$. Thus averaging costs no factor $J$ or count of levels.
Lemma \ref{smooth}
costs $O(e^{-cL})$ and supplies its bound there. On recentering by
$h=B-b$, the mass becomes $e^{-\mu h}H_N$, and the tail becomes
$e^{-\mu h}U(x+h)$. For $x\le L/4$ use the trivial exponential bound
when $x+h<0$ and smoothing up to $L/3$ otherwise. This proves the
entry estimate uniformly over the initial spacings.
\end{proof}

\subsection{Identification at a physical observation time}

\begin{prop}[Population profile]\label{bulk}
From regular states with $B(0)=0$, at any deterministic scaled times
$t_N\to t\ge0$ with $St_N\ge L^{5/2}$, $H_N(St_N)\to0$ in probability and the colour tails
in the moving frame satisfy, locally uniformly in $x$ in probability,
\begin{equation}\label{profiles}
 U_i(x)=\frac{Z_i}{Z}
 \begin{cases}
 e^x,&x\le\log Z,\\
 Z(1+x-\log Z),&x\ge\log Z
 \end{cases}
 +\oo .
\end{equation}
$Z$ is tight and bounded away from zero in probability. On every bounded
physical time interval around the observation the limiting deletion
measure for colour $i$, in the sense of integration in physical time,
is $(Z_i/Z)\delta_{\log Z}$ at each time, with weights and location
evaluated at observation. The same limits hold with the observation
shifted by any bounded physical time.
\end{prop}
\begin{proof}
Put $u=St_N$. Even if $t=0$, the interval of radius $2L^2\log L$
about $u$ lies inside $[L^2,(t+1)S]$ for large $N$. This is the only
lower bound on the observation time that we use.
Fix $H$ and then $K>2H+C_R+1$, with $K>1$. Stop at
either $|B|>H$ or $m>K$. The excursion bounds and regular smoothing,
which starts at time zero, make the exit probability tend to zero in the
successive limits $N\to\infty$ and $H\to\infty$. Every fixed physical
window about $u$ lies before $(t+1)S$ for large $N$. The deletion
measures are
\[
 \one_{\{I(u+s)=i\}}\delta_{m(u+s)}(\dd x)\dd s.
\]
The asserted convergence is against bounded continuous tests on each
fixed time window.

For the following tests move $\chi$ to be zero below $K+1$ and one above
$K+2$. Deletion then vanishes. Retain the original cutoff in \eqref{mean}.
If $|f|+|f'|\le D(1+\ell-y)/L^3$ for $y\ge3L/4$, and $f,f'$ have
polynomial bounds elsewhere, the expected pre-stop bracket rate after
$L^2$ is bounded by
\[
 CD^2L^{-3}\sum_{j\ge0}(1+j)^3e^{-\mu j}
 +\hbox{an exponentially small term}.
\]
Indeed birth and Brownian squares give the integral in \eqref{brack}.
Below $3L/4$ use the pathwise mass bound $C_HL^3$. Above it group by
the integer part of $\ell-y$ and apply \eqref{mean}. The normalized
$n$th sine satisfies these bounds with $D=Cn$, including a bound linear
in $n$ on the lower region.

In particular define
\[
 \widehat Z_i=\frac{2\pi}{\ell^2}\int_D\chi(y)
 \sin(\pi y/\ell)\nu_i(\dd y).
\]
The clipped sine is Lipschitz, so its difference from $Z_i$ is
$O_{H,K}(H_N+L^{-3})$. The eigenvalue difference and the cutoff give
drift $O_{H,K}(1/S)$. At the cutoff both the normalized sine and its
derivative are $O_K(L^{-3})$, while the coordinate weight bounds the
normalized sine integral by $C_H$. The expected pre-stop bracket rate
is $O(1/S)$ by the
preceding estimate. Put $b_L=L^2\log L$. Over an interval of length
$4b_L$, the stopped martingale increment has expected squared supremum
at most $C_{H,K}b_L/S$ by Doob's inequality. The drift contributes at
most $C_{H,K}b_L/S$ in absolute value. Since $b_L/S=(\log L)/L$,
we obtain vanishing oscillation throughout
$[u-2b_L,u+2b_L]$ on surviving paths. This interval starts after $L^2$
for large $N$. At $u$, \eqref{mean} and \eqref{convert} put the sum of
the projections in a compact subinterval of $(0,\infty)$ depending on
$H$, except for a probability bounded by the exit probability plus
$o_{H,K}(1)$. Thus we obtain tightness away from both endpoints, not
a deterministic bound independent of the stopping levels.

We now obtain a pointwise slope bound in every local limit. Let $g$ be a
smooth probability density in $[j,j+1]$, with fixed integer $j>2K+8$.
For any fixed physical offset $s$, propagate $g$ backwards by $b_L$ from
$u+s$. Its first sine term at $u+s-b_L$ is the projection there times
\[
 e^{(k^2-\pi^2/\ell^2)b_L/2}
 \int \frac{\ell}{\pi}\sin(\pi x/\ell)g(x)\dd x,
\]
which tends to $\int xg(x)\dd x$. The higher modes relative to the
positive first kernel cost $o(1)$, since
\[
 \sum_{n\ge2}n^2e^{-(n^2-1)\pi^2b_L/(2\ell^2)}\longrightarrow0.
\]
The integrated cutoff error is bounded independently of $j$ and $g$ in
the limit. Up to lag $L^2$ its bound is
\[
 C_K\int_0^\infty(1+j)v^{-3/2}e^{-cj^2/v}\dd v\le C'_K.
\]
The later part is $O_j(b_L/L^3)$. For $y\ge3L/4$ and lag at most $L^2$,
the propagated test and its derivative cost
$C_j(1+\ell-y)v^{-3/2}e^{-cL^2/v}$. The long kernel gives the same
required bound with $D=C_j$. Elsewhere use a smooth extension for fixed
$g$. The bracket estimate therefore makes the stochastic error $o(1)$.
The width of $g$ affects this estimate only before the limit. It need
not be uniform in the width.

Let $z_i$ be a subsequential projection limit. For each fixed $g$ and
each rational $s$, the preceding estimates give
\begin{equation}\label{slope}
 \left|\langle\nu_i,g\rangle-z_i\int xg(x)\dd x\right|\le C_{H,K}.
\end{equation}
Here the constant is independent of $j$ and of the probability density
$g$. The projection oscillation interval above covers every fixed $s$.

Fix $M$ and set $a=u-M$. The total tilted mass is $L^3H_N$. Its
branching drift is $k^2/2$ times that mass, and deletion only decreases
it. Localization and Fatou make the discounted mass a nonnegative
supermartingale. Thus, for every $\varepsilon>0$,
\[
 \Prob\{a<\tau,\ \sup_{[a,a+2M]}H_N>\varepsilon\}
 \le e^{k^2M}\E[\one_{\{a<\tau\}}H_N(a)]/\varepsilon
 =O((L\varepsilon)^{-1}).
\]
This uses no conditional law at the first large value. Together with
the projection comparison and Doob's inequality, it gives uniform
approximation of $Z_i$ by its observation value on every fixed physical
window. We do not take a supremum over backward martingales.

For compactness, suppose convergence fails with probability bounded away
from zero on localized paths. Select bad paths along a subsequence.
Impose smoothing, projection estimates, and the preceding propagated
estimates at rational offsets for a countable dense set of smooth bumps
on rational intervals. Also impose vanishing martingale increments on
compact time intervals for a countable smooth test family dense locally
in $C^2$. The bracket estimate in Lemma \ref{smooth} gives
$O_{\rm test}(1/N)$ for these tests. Each finite list has vanishing
failure probability on surviving paths. A diagonal choice enforces all
limits without conditioning a martingale on a future event.

Extract projection limits $z_i$, local weak-* limits of
$r_i=\one_{\{I=i\}}\one_{\{x\le m\}}$, and local weak tail limits
uniform in physical time on compact intervals. Indeed, for each test,
subtract its martingale increment from the left endpoint. Equation
\eqref{tail} and $U_i\le e^{\mu x}$ give a uniformly bounded Lipschitz
family after this subtraction. Extract uniform limits by diagonalization
and restore the vanishing increments. The same local bound extends
convergence to all compactly supported continuous tests and bounds the
limit densities by $e^x$. The limits satisfy, for
$s\in\R$,
\begin{equation}\label{ob}
 2\partial_s U_i=U_i''-e^xr_i,\quad
 0\le U=\sum_iU_i\le e^x,\quad 0\le r=\sum_i r_i\le1.
\end{equation}
Also $r=0$ for $x>K$.

The tails and their first spatial derivatives are jointly continuous.
For completeness, write $\mathcal D=\partial_s-\partial_x^2/2$ and
$f_i=-e^xr_i/2$. On an interior rectangle take a smooth cutoff $\eta$
equal to one nearby and compactly supported in a larger rectangle. Then
\[
 \mathcal D(\eta U_i)=\eta f_i+
 (\eta_s+\eta_{xx}/2)U_i-\partial_x(\eta_xU_i).
\]
Convolve with the forward free heat kernel. This identity holds in
distributions by smoothing the compactly supported product, integrating
from before its support, and passing to the limit. The cutoff derivative
terms are smooth inside the smaller rectangle. For $\eta f_i$, the
kernel and its spatial derivative have spatial $L^1$ norms 1 and
$C/\sqrt s$ at lag $s$. Translation continuity in $L^1$ gives joint
continuity. The representative agrees at every time with the weak
limits by continuity against spatial tests. The same identity with zero
source gives smoothness wherever the equation is homogeneous.

Write $U_{i,N}$ for the prelimit tail. The function
$e^{-\mu x}U_{i,N}(s,x)$ decreases in $x$ in the weak sense.
On a mesh cell its values lie between the averages on the next and
previous cells, respectively. These averages converge uniformly in
time on compact intervals. Indeed, approximate each cell indicator by
continuous tests in $L^1$ and use the local bound on the tails.
The uniform continuity of $e^{-x}U_i$ on a slightly larger rectangle
then gives uniform convergence on compact rectangles as the mesh shrinks.
Hence $r=0$ wherever $U<e^x$: a positive deficit excludes a minimum to
the right. The limiting tails grow at most linearly on the right by
Lemma \ref{smooth}. For every smooth compactly supported $g$ we have
\[
 \langle\nu_{i,N},g\rangle
 =\int U_{i,N}(s,x)(\mu g(x)+g'(x))\dd x
 \longrightarrow \int (U_i-\partial_xU_i)(s,x)g(x)\dd x.
\]
The identity follows by integrating up to each particle position.
Thus the limit measure has continuous nonnegative density
$\nu_i=U_i-\partial_xU_i$ at every time.
Apply \eqref{slope} at rational times to probability bumps in every
rational subinterval of $(j,j+1)$. Shrink those intervals to each
noninteger point. Continuity supplies integer points and all real times.
Consequently $|\nu_i(s,x)-z_ix|\le C_{H,K}$ far to the right, uniformly
in time. This pointwise bound does not follow from unit-bin masses alone.
The exact inversion
\[
 U_i(s,x)=\int_0^\infty e^{-y}\nu_i(s,x+y)\dd y
\]
follows from $\nu_i=U_i-\partial_xU_i$. Smoothing rules out the boundary
term. Thus $U_i(s,x)=z_ix+O(1)$ uniformly on the right and in time.

Put $z=\sum_i z_i>0$, $a=\log z$, and let $V$ be the uncoloured
profile in \eqref{profiles}. Its derivative is continuous at $a$, so
its second derivative has no atom there. The difference $w=U-V$ is
bounded on the whole line uniformly in time. On $U>V$ necessarily
$x>a$, because $U\le e^x$, and $\mathcal Dw=-e^xr/2\le0$. On $U<V$,
$r=0$ and $\mathcal Dw\ge0$. Apply $\mathcal D$ to
$\sqrt{w^2+\varepsilon^2}$ after local mollification. Remove the
mollification at fixed $\varepsilon$ using local $L^1$ convergence of
the sources, then send $\varepsilon$ to zero. Thus $|w|$ is a bounded
heat subsolution.

Compare on $(-D,\infty)$ from time $s-M$. The boundary costs at most
$e^{-D}$ and the initial bound is multiplied by Brownian survival above
$-D$ for time $M$. For a direct comparison first mollify the subsolution
on the full plane and impose a right boundary. Its hitting probability
vanishes as that boundary tends to infinity for fixed $M$. Send $M$ and
then $D$ to infinity. Thus $U=V$, and \eqref{ob} gives
$r=\one_{\{x<a\}}$ almost everywhere.

On $x>a$ the continuous nonnegative densities $\nu_i$ sum to
$z(x-a)$ and are caloric. Subtract $z_i(x-a)$. Their differences are
bounded uniformly in time by the slope estimate. Start a Brownian motion
at $x>a+\varepsilon$ and stop at $a+\varepsilon$ or time $M$, imposing
a finite right boundary first. At the left boundary both terms lie in
$[0,z\varepsilon]$. Survival to time $M$ costs at most
$C(x-a)/\sqrt M$ by reflection. Send the right boundary to infinity,
then $M\to\infty$, then $\varepsilon\downarrow0$. Each difference is
zero. On the left the densities sum to zero. Integration identifies
all tails, and the equation gives $r_i=(z_i/z)r$.

Finally, the prelimit measure $-\partial_xr_i$ is exactly physical time
measure times the point mass at $m$ when $I=i$, and zero otherwise.
Its vague limit is $(z_i/z)\delta_a\dd s$. To rule out mass escape,
choose a smooth compactly supported spatial cutoff with values in
$[0,1]$ equal to one near $a$. Test
first with smooth time cutoffs approximating the fixed interval. The
endpoint error is bounded by the lengths of the discarded strips because
each time marginal is dominated by $\dd s$. The sum of cutoff integrals
tends to the full interval length. This also excludes escape to minus
infinity. It gives weak convergence for bounded continuous deletion tests
after clipping above $K$, but makes no claim about the colour at one
deterministic time. The identified limits contradict the selected bad
paths. Remove localization to prove the proposition.
\end{proof}

\section{The marked evolution}\label{marked}

We work in the frame moving at speed $\mu$.  The estimates in
Sections \ref{products}--\ref{profile} are used throughout.  In
particular, the deletion-measure convergence in Proposition
\ref{bulk} is a statement about integration over physical time, not
about the colour of the minimum at one split.

Suppose first that the initial states are regular, that $B(0)$ is
bounded, that $H_N(0)\to0$, and that the initial colour vector
converges to $\mathbf z\ge0$ with $z=\sum_i z_i>0$.  A bounded
recentring preserves the required regularity.  Put
\[
 \lambda_i=C_*e^{-b_i},\quad f_\lambda(\mathbf z)=e^{-\lambda\cdot\mathbf z},
 \quad p_i=z_i/z .
\]
The operator on positive exponential tests is
\begin{equation}\label{gen}
 \calL f_\lambda=\pi^2 f_\lambda\sum_i
       \lambda_i z_i\log(\lambda_i z/C_*),
\end{equation}
with value zero at $z=0$.  We first derive its forward equation.

\paragraph{Two origins.}
Let $D_L(x)=\sin(k[x]_0^L)/k$ and $c_N=NS e^{-\mu L}$.
Then $D_L$ is one-Lipschitz and $c_N\to1$.  Direct substitution
in the definitions of $q$, $Z$ and $H_N$ gives, for every real $b$,
\[
 \sum_jq(X_j-b)=c_N e^{-\mu b}
       \left\{\frac{Z}{2\pi^2}+E_b\right\},\qquad
 |E_b|\le(2+|b|)H_N .
\]
Each particle contributes $e^{\mu(X_j-L)}/c_N$ to $H_N$.
Thus $H_N\to0$ forces $L-X_{\max}\to\infty$.  For bounded $B$,
the displayed identity at $b=B$ gives
\[
 Z=2\pi^2 e^B+o(1).
\]
The limiting deletion location is instead $\log Z$.  These two
origins differ by $\log(2\pi^2)$.

For bounded $b_i$, the wave estimate and its boundary normalization
give, uniformly on the positive side away from the tip,
\[
 w_L(X_j-b_i)=(A+o(1))e^{\mu(X_j-b_i-L)}D_L(X_j-b_i).
\]
The sum of the absolute negative-side contributions is $O(S^{-1})$.
The positive sum is bounded by the displayed coordinate identity.
Its largest summand tends to zero, since
$D_L(x)\le L-x$ on $[0,L]$ and $L-X_{\max}\to\infty$.
Expanding the logarithm of the product therefore proves the second
part of \eqref{convert}, including when some colour masses vanish.

\paragraph{Averaging the deletion drift.}
At a split of colour $j$, the extra factor before deletion is
$1-w_L(X_j-b_j)$.  The wave equation cancels the motion and
pre-deletion branching drift.  Deleting the minimum divides by its
factor, including when the minimum itself splits.  This gives exactly
\eqref{dr}. For clarity, first bound $|B|$ by a fixed $H$ through
$(t+1)S$. Lemma \ref{down} and the upward estimate make the failure
probability arbitrarily small. Include the smoothing event of Lemma
\ref{smooth} after subtracting $h=B(0)$. Take $K$ large enough to
bound $m$ there and larger than $H+\log(2\pi^2)+1$.
To apply Proposition \ref{bulk} in the original coordinates, note that
subtracting $h$ multiplies $H_N$ by $e^{-\mu h}$ and changes $Z_i$ to
$e^{-\mu h}(Z_i+O(|h|H_N))$ by the Lipschitz bound on $D_L$.
Adding $h$ back therefore restores the predicted deletion location
up to $o_P(1)$ and leaves the limiting proportions unchanged.
For varying bounded $h$, take subsequences on which $h$ converges.

On $m\le K$, for fixed $K$ and $b_i$,
\[
 NS\frac{w_L(m-b_i)}{1-w_L(m-b_i)}
       = A(m-b_i)e^{m-b_i}+o(1)
\]
uniformly down to $m=-\infty$.  The negative continuation gives
the uniform tail bound $C(1+|x|)e^{x/2}$ after multiplication by
$NS$.  On a bounded-$B$ localization the sum of the absolute wave
values is bounded.  Hence the average factor in \eqref{dr} is
$1+O(N^{-1})$.  The denominator at the minimum differs from one
by $O_{K,\mathbf b}(e^{-\mu L})$.

Write $G(v)$ for \eqref{dr} evaluated at physical time $v$.
For $0\le s\le t$ put $u=Ss$ and
$\bar G(s)=\int_0^1 G(u+r)\,\dd r$. Localize through $(t+1)S$.
Fubini gives
\[
 \int_0^t(\bar G(s)-G(Ss))\,\dd s
 =\frac1S\int_0^1\left(\int_{St}^{St+r}G(v)\,\dd v
             -\int_0^rG(v)\,\dd v\right)\dd r .
\]
On a fixed localization, the integrated error from replacing this
average by the original scaled-time integral is bounded by the two
endpoint strips, each of width $S^{-1}$.  On the complement,
\eqref{ui} and Cauchy--Schwarz bound the expected absolute error by
$C_T$ times the square root of the complement probability.  The
same argument removes a short initial scaled interval.

At each fixed $s>0$, the maximal estimate for $H_N$ in the proof
of Proposition \ref{bulk} gives $\sup_{0\le r\le1}H_N(u+r)=o_P(1)$
on surviving paths. The projection oscillation estimate there gives
$\sup_{0\le r\le1}|Z_i(u+r)-Z_i(u)|=o_P(1)$ on the same event.
Thus we can replace $F_{\mathbf b}(u+r)$ by
$f_\lambda(\mathbf Z(u))$ inside the average with error $o_P(1)$.
Indeed, the remaining factors together are bounded on the localization.
Only the minimum and its colour still vary in the leading term.
Proposition \ref{bulk} now applies to the continuous
deletion tests $(x-b_i)e^{x-b_i}$, extended by zero at $-\infty$
and clipped above $K$. The clipping does not affect the prediction
with probability tending to one on the localization, since
$\log Z=B+\log(2\pi^2)+o_P(1)$ there at $u$.
On the localization, the averaged drift
differs in probability by $o(1)$ from
\[
 \frac A2 f_\lambda\sum_i p_i z e^{-b_i}(\log z-b_i)
 =\pi^2 f_\lambda\sum_i\lambda_i z_i
        \log(\lambda_i z/C_*).
\]
The right side extends continuously by zero at $z=0$ and is bounded
for fixed positive $\lambda_i$.  Integrate the bounded localized
error in expectation first.  Then remove the complement using
\eqref{ui}.  No uniform integrability assertion at an individual
split is used.

\paragraph{Extraction of the forward law.}
For every strictly positive integer vector $\lambda$, the preceding
localization and \eqref{ui} give a common modulus of continuity up
to an arbitrarily small error.  On a scaled interval of length
$\delta$, the bound has the form
$C_K\delta+C_T\Pr(\hbox{localization fails})^{1/2}$.
Choose the failure tolerance first and then $\delta$.  A diagonal
extraction gives uniform limits of all these expected products.
If $t_N\to t>0$, then $St_N/L^{5/2}=L^{1/2}t_N\to\infty$.
Apply Proposition \ref{bulk} after subtracting $h=B(0)$.
In that frame $H_N(St_N)=o_P(1)$ and the total mass is tight
and bounded away from zero in probability. Restoring the frame
multiplies the total by $e^{\mu h}$ up to $o_P(1)$. This factor
and its reciprocal are bounded. Each colour mass lies between
zero and the total, so the vector is tight. By \eqref{convert}
and localization of $B$, its Laplace transform differs from the
expected product by $o(1)$. Indeed the survival probabilities on
the positive half-line lie in $[0,1]$. On the negative half-line
the continuation has absolute value at most $Ce^{-\mu L}$, since
$(1+|x|)e^{\mu x}$ is uniformly bounded there for large $N$.
Thus even outside the localization,
\[
 |F_{\mathbf b}|\le (1+Ce^{-\mu L})^N\le \exp(Cc_N/S).
\]

The positive integer transforms determine any such law.  Indeed,
set $u_i=e^{-z_i}$.  They are the polynomial moments of the measure
weighted by $\prod_i u_i$ on the closed cube.  Polynomial density
determines that weighted measure.  Division on the open region
$u_i>0$ recovers the original probability measure.  A finite
subsequential mass law has total probability one there.  The same
argument applies to the deterministic initial vector.

Write $\rho_t$ for these limiting laws, with $\rho_0=\delta_{\mathbf z}$.
For $t_j\to t\ge0$, take a subsequential limit of the images of
$\rho_{t_j}$ on the compact cube. Continuity of the integer transforms identifies its
weighted measure with that at $t$.  Division already recovers
probability one, so no mass escapes to a zero face.  Thus the mass
laws are weakly continuous, including at zero.  Bounded convergence
in time now gives, initially for positive integer parameters,
\begin{equation}\label{forward}
 \rho_t(f_\lambda)=f_\lambda(\mathbf z)+
       \int_0^t\rho_s(\calL f_\lambda)\,\dd s .
\end{equation}
In fact, fix any $\lambda_i>0$ and set $b_i=\log(C_*/\lambda_i)$.
The integer tests already give weak convergence along the extracted
subsequence at every positive time. Thus the endpoint expectations
for these new translates converge by the same product bound and
\eqref{convert}, including at the initial state. In the integrated
drift, \eqref{gen} is bounded and continuous, so bounded convergence
again applies after the averaging estimate. Taking expectations in
\eqref{dr} now gives \eqref{forward} without further extraction.
For $t_N\to t>0$ the same endpoint argument applies. The extra
drift interval costs $O_K(|t_N-t|)$ on the localization, and
\eqref{ui} controls its complement as before.

\subsection{Inversion and uniqueness}

On exponential tests the operator in \eqref{gen} is also
\begin{align}
 \calL f={}&\beta\,\mathbf z\cdot\nabla f+
 \pi^2\int_0^\infty\sum_i p_i
 \left[f(\mathbf z+rz\mathbf e_i)-f(\mathbf z)
 -rz\one_{\{r\le1\}}\partial_i f(\mathbf z)\right]
       \frac{\dd r}{r^2},\label{intgen}\\
 &\beta=\pi^2(\log C_*+\gamma-1).\nonumber
\end{align}
For $a>0$, integration by parts gives
\[
 \int_0^\infty\frac{e^{-ar}-1+ar\one_{\{r\le1\}}}{r^2}\,\dd r
 =a\left[-1+\int_0^\infty
 \frac{\one_{\{r\le1\}}-e^{-ar}}r\,\dd r\right]
 =a(\log a+\gamma-1).
\]
The last equality follows by scaling and
$-\Gamma'(1)=\gamma$.  Substitution with $a=\lambda_i z$
establishes \eqref{intgen}.

We extend \eqref{forward} to the tests needed below.  For a twice
continuously differentiable bounded function $h$ on the closed
orthant, write
\[
 D(h)=\sup_{\mathbf x}\bigl(|h|+z|\nabla h|+z^2|\nabla^2 h|\bigr),
 \qquad z=\sum_i x_i.
\]
Let $J$ denote the integral in \eqref{intgen}, including $\pi^2$.
Along a jump segment the total mass is at least $z$.  Taylor's
formula bounds its compensated part by $Cr^2D(h)$ for $r\le1$.
For $r>1$ the two function values cost at most $2D(h)$.
Consequently $\|Jh\|_\infty\le CD(h)$, and the same norm controls
the radial drift.

Take $h$ smooth with bounded support on the closed orthant.  With
$u_i=e^{-x_i}$, the function
$H(\mathbf u)=h(-\log u_1,\ldots,-\log u_d)/\prod_i u_i$
extends smoothly by zero near each face $u_i=0$.  Approximate $H$
in $C^2$ on the cube by polynomials $P_m$.  Then
$e^{-z}P_m(e^{-x_1},\ldots,e^{-x_d})$ is a finite sum of allowed
positive integer exponential tests.  Its error in $D$ tends to zero,
since $(1+z^2)e^{-z}$ is bounded.  This proves the forward identity
for $h$.

For completeness, tensor Bernstein polynomials provide the $C^2$
approximation.  A derivative of order at most two replaces sample
values by the corresponding mesh-$1/m$ forward differences.  After
multiplication by $m^{|\alpha|}$, each difference averages the
corresponding derivative over successive mesh increments.  The
remaining factorial multiplier tends to one.  The sampling points
have independent binomial coordinates and mean squared distance
$O_d(m^{-1})$ from $\mathbf u$, uniformly on the cube.  Uniform
continuity of the derivatives proves convergence through the faces.

Let $l=\log z$, let $g$ be a polynomial on the simplex, and take
$h(\mathbf x)=z^{i\theta}g(\mathbf x/z)$.  Multiply by
$\psi((\log z)/R)$, where $\psi$ is smooth, compactly supported,
and equals one near zero.  Extend the product by zero at the origin.
It vanishes in a neighbourhood of the origin for each fixed $R$.
An absent colour causes no singularity: only the total mass occurs
in the denominator.  The cutoff tests have uniformly bounded
$D$ for $R\ge1$: derivatives of $\log z$ and $x_i/z$ cost at most
$C/z$ and $C/z^2$ at orders one and two.  At each positive mass the
values and first two derivatives eventually agree with those of $h$.
After division by $r^2$, the jump bounds give the integrable majorant
$C\min(1,r^{-2})$ independently of the state and $R$.  Apply dominated
convergence first in $r$, then against $\rho_s(\dd\mathbf x)\,\dd s$.
Each time marginal gives the origin probability zero.  Thus the forward
identity holds for $h$.

At a jump, write $y=\log(1+r)$ and $p=r/(1+r)$.  The proportions
become $\mathbf p'_i=(1-p)\mathbf p+p\mathbf e_i$, with parent $i$
chosen with probability $p_i$.  The mean linear change of the
proportions is zero.  Also
\[
 \int_0^\infty\frac{\log(1+r)-r\one_{\{r\le1\}}}{r^2}\,\dd r=1.
\]
For this identity integrate by parts on each side of $1$: the jump
of the numerator gives one, while the remaining logarithmic
integrals are $-\log2$ and $\log2$.  Therefore the generator on
$e^{i\theta l}g(\mathbf p)$ is $e^{i\theta l}$ times
\begin{equation}\label{matrix}
 i\theta v_*g+\pi^2\int_0^\infty
 \left[e^{i\theta y}\sum_i p_i g(\mathbf p'_i)-g
              -i\theta y g\right]\frac{\dd r}{r^2}.
\end{equation}

For a monomial of degree $n$, independently mark each factor with
probability $p$.  Unmarked factors retain their colours.  Marked
factors request one common parent colour, drawn from $\mathbf p$.
Zero and one mark reproduce the original monomial after averaging.
Two or more marks give zero for incompatible requested colours and
otherwise replace their factors by one parent factor.  Hence the
degree does not increase.  At zero the integrand in the monomial
basis is $O_{n,\theta}(r^2)$, and at infinity it is
$O_{n,\theta}(1+y)$.  The finite matrix is therefore well defined.
Its integral equation has the unique matrix-exponential solution.
Fourier uniqueness in $l$ determines the finite measures weighted
by each polynomial $g$.  Polynomial density on the compact simplex
then determines the joint law, without a moment assumption on $l$.

For a check on the common clock, take $g=p_1p_2$.  The parent
average changes it to $(1-p^2)p_1p_2$.  Relative to the scalar
Fourier exponent, the additional exponent is
\[
 -\pi^2\int_0^1(1-p)^{-i\theta}\,\dd p
 =-\frac{\pi^2}{1-i\theta}.
\]
At $\theta=0$ the pair rate is $\pi^2$.  Independent displacement
and merger clocks instead give $-\pi^2$ at every $\theta$.

Conversely, retain jumps $r\ge\delta$ in \eqref{jump}.  Add their
log jumps, subtract their integrated log jump, and add drift $v_*$.
Read the points backwards and independently mark each current block
with probability $p$.  The Poisson series, including the uniform
order of point times conditional on their count, gives the truncated
matrix exponential.  The omitted centered displacement has variance
at most $\pi^2t\delta$.  The probability of an omitted merger is at
most $\pi^2t\binom n2\delta$. At each point draw fresh independent
uniforms for all $n$ indices. Mark a block if the uniform at its
least index is below $p$. The expected number of points in time $t$
with at least two uniforms below $p$ is at most
$\pi^2t\binom n2\int_0^1 p^2\,\dd p/p^2$.
Only these finitely many points can change any partition.
Removing the cutoff gives the stated joint
experiment.  The finite matrices converge in norm, so their
exponentials are continuous in elapsed time and initial proportions,
including zero proportions.

\subsection{Sampling and new labels}

Let $c>0$ solve $(1+c)e^{-c}=1/2$, and put
$m_0=\log(2\pi^2)+c$.  Call a state ready when, after recentering
at $B$, its regularity constants are tight, $H_N\to0$, and its
median tends to $m_0$.  These conditions depend only on gaps.  The
coordinate identity gives total projection $2\pi^2+o_P(1)$ in that
frame.  Each projection summand is bounded by
$C(L-X)e^{-\mu(L-X)}$ on the strip and vanishes outside it.
Consequently the maximum normalized particle projection tends to zero.

Start a transition from deterministic ready states whose initial
proportions tend to $\mathbf p$, and let its duration divided by $S$
tend to $t>0$.  The profile and conversion give, in the initial
frame,
\[
 B_{\rm end}=\log Z_{\rm end}-\log(2\pi^2)+o_P(1),\qquad
 Q_{\rm end}=\log Z_{\rm end}+c+o_P(1).
\]
For the median use the limiting untilted tail, equal to one to the
left of $\log Z$ and to $(1+y)e^{-y}$ at $\log Z+y$ for $y>0$.
Apply the profile at $c\pm\epsilon$ and use tightness of $\log Z$.
The empirical frequency of each inherited colour is its projection
proportion plus $o_P(1)$: on $|\log Z|\le D$, use the profile at
$-D-1$, then send $D$ to infinity.

The end state is ready.  A bounded shift multiplies $H_N$ by a
bounded factor, while smoothing on $[0,L/3]$ and the trivial negative
tail bound give regularity after recentering.  The Lipschitz property
of $D_L$ shows that shifting the projections, after removal of the
common exponential factor, costs at most $C_DH_N$ in total absolute
error.  Their sum stays bounded away from zero in probability.

For a polynomial $g$ of degree at most $n$, let $K_t(\theta)g$ be
the limiting expectation of the terminal polynomial multiplied by
$e^{i\theta(Q_{\rm end}-Q_{\rm start})}$.  The initial total mass
equals $2\pi^2+o(1)$ and the median relation cancels its logarithm.
Thus $K_t(\theta)=e^{tA_\theta}$, where $A_\theta$ is the matrix
in \eqref{matrix}.  The convergence is uniform on states with a
fixed regularity bound and with $H_N$ and the median error bounded
by a sequence tending to zero.  Otherwise choose violating states,
extract convergent proportions on the compact simplex, and apply
the deterministic transition and matrix continuity.  The same
contradiction proves uniformity for durations converging to $t$ and
for output readiness.  For random ready inputs choose a slowly
decreasing error threshold and discard large regularity constants
last.

Fix the sample size $n$.  At each partition observation before the
terminal sample, independently give each particle a uniform label in
$\{1,\ldots,n\}$, independently across particles and times.  Append
the label to the existing tuple.  If $a_j$ are normalized weights of
particles with an old tuple $c$, the new mass for $(c,h)$ has
conditional mean $\sum_j a_j/n$ and variance at most
$\sum_j a_j^2/n$.  The denominator is the total over all tuples.
The maximum particle weight tends to zero, so every new tuple mass
equals the old mass divided by $n$, up to $o_P(1)$.  A union bound
handles the fixed set of tuples.  No division by an old tuple mass
is needed.

Take the ordered union of observation times with $0$ and $T$.
Products of terminal tuple frequencies describe an ordered sample,
with error at most $\binom n2/N$ by coupling sampling with and
without replacement.  Work backwards across the finite grid.  Each
interval applies the corresponding matrix $K_t(\theta)$.  At a
label boundary substitute $p_{(c,h)}=p_c/n$.  In the marking
expansion, incompatible tuple requests give zero, and compatible
merged requests retain one tuple.  Thus the substitution charges
$1/n$ once per current block for its requested last label and then
removes that label.  A merger requires agreement only of labels that
have not yet been removed.

To justify this recursion, start with the terminal draw monomial.
Replace empirical frequencies by projection proportions using the
profile at the last endpoint. The error tends to zero in $L^1$
since the monomial is bounded. Suppose the remaining test at the
right endpoint of an interval is a fixed polynomial in the proportions.
Condition on the labelled population and its past at the left endpoint,
after any new labels there. The Fourier factors for earlier intervals
are measurable and have modulus one. By the Markov property and the
uniform transition estimate, the conditional expectation of the current
Fourier factor times the test equals $K_t(\theta)g$ up to $o(1)$ in
$L^1$. Here $t$ is the interval length and $g$ the remaining polynomial.
At a label boundary the variance bound above and uniform continuity
justify the substitution in this new polynomial in $L^1$. The resulting
test is again a fixed polynomial. The tower property thus adds only
finitely many vanishing errors, without conditioning on future increments.
This identifies all mixed
Fourier transforms for the label experiment, including increments
on both sides of a partition observation.

Conditional on the unlabelled tree and sample, let $\pi$ be the
true ancestor partition and $\sigma$ the equality partition of the
labels at one observation.  Then
\[
 K(\pi,\sigma)=\one_{\{\pi\text{ refines }\sigma\}}
                  \frac{(n)_{|\sigma|}}{n^{|\pi|}}.
\]
The numerator counts injections of the blocks of $\sigma$ into the
labels.  In refinement order this matrix is triangular with positive
diagonal.  Independent labels at $k$ observations give its $k$-fold
tensor power.  This remains true after weighting by any bounded
function of the unlabelled positions.  Invert the fixed matrix after
taking limits of the label probabilities.  Fourier uniqueness gives
the candidate displacement law on each true-partition event.
Summing over partitions gives convergence of the unconditional
characteristic functions to that of the Poisson construction.
Hence the displacements are tight by the continuity theorem.
Every joint subsequential limit has the identified transforms
on the finite set of partition histories, which proves convergence.
The terminal partition is discrete.
For $T=0$ no earlier partition needs identification.

Finally $\dd r/r^2=\dd p/p^2$.  A specified set of $j\ge2$ among
$b$ blocks merges at rate
\[
 \pi^2\int_0^1p^{j-2}(1-p)^{b-j}\,\dd p
 =\pi^2\frac{(j-2)!(b-j)!}{(b-1)!}.
\]
The equality follows by repeated integration by parts.  Joint
survival tests for censored pair times are finite partition tests.
They determine the limiting law on the compact cube, including any
atom at the censoring horizon.

\paragraph{Entry and the sine preparation.}
For arbitrary starts begin Lemma \ref{entry} at $a_N-2L^{5/2}$.
The waiting assumption makes this time nonnegative eventually.
Choose its window index independently before the evolution, and
condition at the selected endpoint only on the past and the index.
The remaining physical duration to $a_N$ is between $L^{5/2}$ and
$2L^{5/2}$. Apply Proposition \ref{bulk} with $t=0$ to the recentered
state. Its conclusion and smoothing give readiness uniformly over
these durations and regular states with the entry constant. Otherwise
a deterministic violating sequence would contradict the proposition
or the smoothing bound. Invariance gives readiness at zero by
running the invariant gaps through the same preparation interval.
Existence of the invariant gap law is a separate finite-$N$ input.

For the independent sine density, the normalizer is
$C_L=(1+k^2)/(k(1+e^{-L}))$. Since $(1-\mu)L=o(1)$, the factor
$e^{(\mu-1)x}$ tends uniformly to one on the strip. Thus
\[
 \E H_N\le C_L L/L^3=O(L^{-1}),\qquad
 \E Z=(1+o(1))\frac{2\pi C_L}{L^2}\int_0^L\sin^2(kx)\dd x\to1.
\]
Independence and the sine bound
give
\[
 \operatorname{Var}Z\le
 \frac{4\pi^2C_L}{NL^4}\int_0^L e^{(2\mu-1)x}\sin^3(kx)\,\dd x
 =O(L^{-3}).
\]
Indeed $\sin(kx)\le\pi(L-x)/L$, $2\mu-1\ge1/2$, and
$e^L/N=O(L^3)$. Thus $Z\to1$ in probability. To locate $B$ without
assuming its tightness, put $b_0=-\log(2\pi^2)$. At the fixed shifts
$b=b_0\pm\epsilon$ the coordinate sum $\sum_j q(X_j-b)$ tends in
probability to $e^{\mp\epsilon}$, since $H_N\to0$ in probability.
Monotonicity brackets $B$ between these shifts with probability
tending to one. Thus $B\to b_0$ in probability.
The density converges to $xe^{-x}$ by
domination by $Cxe^{-x}$.  Binomial variance at $c\pm\epsilon$
gives convergence of the median to $c$ before recentering.  At
integers $j\le L/3$ the tail probability is at most
$C(1+j)e^{-j}$.  Chebyshev bounds the probability that its empirical
value exceeds twice this bound by $Ce^j/N$.  Summing over these
integers and interpolating by monotonicity gives regularity after the
bounded recentering.  This proves readiness at time zero.

\paragraph{Comparison with Maillard.}
Take odd $N$ so that the median ranks agree. With binary offspring,
\cite[Theorem 1.1]{maillard} uses the same rate $1/2$, initial law
and linear centering. Subtracting the initial median removes the
constant $c$ above. The two clocks differ, and finite-dimensional
convergence alone does not permit moving the observation times.
Instead let $X_N(u)$ be the median displacement minus $\mu u$,
$h=\log N$ and $b_N=(L/h)^3$. For bounded continuous $f$,
\[
 \int_0^T\E f(X_N(L^3t))\dd t
 = b_N^{-1}\int_0^{b_N T}\E f(X_N(h^3s))\dd s.
\]
Since $b_N\to1$, replacing $b_N$ by one on the right costs $o(1)$.
Dominated convergence identifies the integrated expectations of the
two limits for every $T$. Stochastic continuity identifies their
one-time laws, hence their laws as L\'evy processes. In particular,
if $c_M$ denotes the drift in \cite[(1.2)]{maillard}, compensating
only jumps of height at most one, then
\[
 v_*=c_M+\pi^2\int_1^\infty \frac{ye^y}{(e^y-1)^2}\dd y.
\]

\subsection{Founders at one point}\label{founders}

Suppose all founders start at zero, and shift coordinates so that
their common position is $x_0=3\log L$.  Set $T_L=L^{5/2}$ and
$K=x_0-1$.  We first bound $B$ below throughout $[0,T_L]$ in
probability.  Start $\lfloor\eta N\rfloor$ independent branching
systems at $x_0$, killed at $K$ and at $L$.  Pair every lower
particle with a different selected particle at least as far right.
Use common Brownian increments and split clocks for pairs.  Restore
the pairing in sorted order after events.  An extra upper split cannot
decrease an upper rank.  A paired split preserves domination before
the $N$ largest upper particles are kept, provided the lower count
does not exceed $N$.  A lower absorption only removes a lower
particle.  Thus rank domination holds until lower overflow.

Write $a=L-K$.  By conjugating the branching heat equation, the
expected density per founder at $y$ is
$e^{\mu(x_0-y)}$ times the tilted Dirichlet kernel on $(K,L)$.
Here $a/L\to1$ and its first exponent is nonpositive.  The kernel
estimates give expected population at most $C(1+s)^{-3/2}$ for
$1\le s\le L^2$ and at most $CL^{-3}$ afterwards. Indeed, writing
$v=y-K$, the half-line reflection formula bounds the short-time
kernel by
\[
 e^{k^2s/2}(2\pi s)^{-1/2} e^{-(v-1)^2/(2s)}(1-e^{-2v/s})
 \le C v s^{-3/2}.
\]
For $s\ge L^2$, bound the two sines in mode $j$ by $j\pi/a$
and $j\pi v/a$. The exponential factor is at most
$e^{-(j^2-1)\pi^2/2}$, giving $Cv/L^3$ after summation.
In both bounds the integral of $v e^{\mu(1-v)}$ is uniformly finite.
For $s\le1$
use the free kernel.  Integrating the birth rate through $T_L$
gives at most $C$ births per founder in expectation.  For
$\eta<1/2$, Markov's inequality bounds lower overflow by $C\eta$.
The upper absorption is part of the lower process.  No upper-hit
flux estimate is needed.

For each lower particle set
\[
 h(y)=\frac{e^{\mu y}\sin(\pi(y-K)/a)}{NL^2},\quad
 W(s)=\sum h(y),\quad
 \rho=\frac{\pi^2/a^2-k^2}{2}.
\]
The branching generator sends $h$ to $-\rho h$, and $h$ vanishes
at both absorbing boundaries.  Localization and the bracket bound
below show that $e^{\rho s}W(s)$ is a martingale.  Its initial value
tends to $\pi\eta$, and $\rho T_L=O(\log L/\sqrt L)$.

The expected bracket through $T_L$ is $O(\eta T_L/L^3)$.  To see
this, the bracket rate is the sum of $h'^2+h^2/2$, up to the
bounded time factor.  On $y\ge3L/4$, the expected tilted measure in
a unit interval is at most $C\eta(1+L-y)$.  For short times use the
Dirichlet kernel bound
\[
 C(1+L-y)s^{-3/2}e^{-cL^2/s}
\]
and $e^{\mu x_0}\le CL^3$; for long times use the first-mode
bound.  The multiplier from the squared weight is at most
$Ce^{\mu y}(1+L-y)^2/(NL^6)$.  Sum the resulting geometric series
from the top.  Below $3L/4$ this multiplier is exponentially
small even after polynomial losses, while the expected total tilted
mass is at most $C\eta L^3$ by free-kernel domination up to $L^2$
and the first-mode bound afterwards.  These estimates also justify
the martingale by localization.

For fixed $\eta$, Doob's inequality gives
$\inf_{s\le T_L}W(s)\ge\pi\eta/2$ with probability tending to one.
Since $\sin(\pi(y-K)/a)\le C\min(y,L-y)/L$, we have $h(y)\le Cq(y)$.
On no overflow, rank domination and monotonicity of $q$ give
$\sum_jq(X_j)\ge c\eta$ throughout the interval.  The logarithmic
derivative bounds for $q$ then bound $B$ below by a constant
depending only on $\eta$.  First let $N\to\infty$ and then let
$\eta\downarrow0$.  This proves the lower bound in probability.

For the largest founder contribution, $B(0)=O(\log\log L)$ in
these coordinates.  Choose $H=C\log\log L$ large enough that
Lemma \ref{up} makes the stop at $B>H$ have probability $o(1)$.
Use $\ell=L+H+4$ and the stopped projection $\widehat Z$ of the
proof of Proposition \ref{bulk}, separately for each founder.
Use the original fixed lower cutoff of \eqref{mean}, not the one
above the stopped minimum. For $3L/4\le y\le\ell$ the initial contribution
to the expected tilted mass on $[y,y+1]$ before stopping is at most
\[
 C L^3 x_0(1+\ell-y)
 \begin{cases}
 s^{-3/2}e^{-cL^2/s},&0<s\le L^2,\\
 L^{-3}e^{C(1+H)T_L/S},&L^2<s\le T_L.
 \end{cases}
\]
Indeed the initial tilted mass is at most $L^3$. Integrate the
mixed kernel derivative from both endpoints for short times and
use the sine series afterwards. For the cutoff source the corresponding
bound is $C(1+\ell-y)$ times
\[
 \int_0^{L^2}s^{-3/2}e^{-cL^2/s}\,\dd s
 +T_LL^{-3}e^{C(1+H)T_L/S}=O(1).
\]
Here the cutoff coordinate stays bounded, so the same mixed derivative
controls the kernel and its first derivative in that coordinate.
The bracket sum near the top thus costs at most
$C(1+x_0)e^{\mu(H+4)}L^{-3}$ per unit time.
Below $3L/4$ the total tilted mass is polynomial in $L$ by the
upper stop and the definition of $B$. Summing the Brownian and birth bracket estimates over
founders gives
\[
 \E\sum_i[ M_i]_{T_L}\le
 C\frac{(\log L)^C}{\sqrt L}+o(1).
\]
The deletion-square contribution occurs in one founder at a time
and is exponentially small by \eqref{bm}.  Each initial projection
is $O((1+\log L)/N)$.  Its upper drift is at most
$C(1+H)\widehat Z_i/S+C/S$.  Doob's inequality gives
$\E\sum_i\sup_{s\le T_L}|M_i(s)|^2=o(1)$.  Gronwall's inequality
then yields
\[
 \max_i\sup_{s\le T_L}\widehat Z_i(s)=o_P(1).
\]

At the entry endpoint let $b=B$.  On $-d\le b\le H$, remove the
common factor $e^{-\mu b}$ from the projections after recentering.
The total recentered sine projection tends to $2\pi^2$ by conversion
in the $b$ frame.  Multiplication back by $e^{\mu b}$ gives a lower
bound $\pi^2e^{-d}$ with probability tending to one.  On entry
success, $H_N$ in the original frame is at most
$e^H L^{-1/3}$ up to a fixed constant.  Changing sine length and
translating the clipped arguments costs at most
$C(1+H+d)H_N$ after summing absolute errors over founders. Indeed,
the function $a\sin(\pi[x]_0^a/a)/\pi$ is uniformly Lipschitz in
both arguments. Its derivative in $a$ on $0<x<a$ is
$(\sin u-u\cos u)/\pi$ with $u=\pi x/a$. The normalization
factor $(L/\ell)^3$ differs from one by $O((1+H)/L)$ and multiplies
a function bounded by $C L$. The
cutoff costs $O(L^{-3})$, because affected particles have bounded
original position and the sine there is $O(L^{-1})$.  Hence the
largest normalized founder projection tends to zero, first with
fixed $d$ and then with $d\to\infty$.

Assign independent uniform labels in $\{1,\ldots,n\}$ to the
founders at zero and carry them to entry.  Conditional on founder
weights, the variance of each label proportion is bounded by the
largest normalized founder weight.  Each label therefore has
proportion $1/n+o_P(1)$.  Entry regularity and $H_N=o_P(1)$ suffice
for the first positive-time transition with Fourier parameter zero.
Its elapsed time divided by $S$ tends to the first positive grid time.
Thus founder labels act as a label boundary at time zero.  The same
fixed-matrix inversion proves the last assertion of Theorem
\ref{joint}.  This argument makes no displacement assertion from
the coincident configuration.

\section{Ancestry given the ranked paths}\label{memory}

Include all splitting times and splitting ranks in the ranked history,
but not the particle names. Conditional on this history, let $K_{t,s}$
be the stochastic matrix whose row $i$ is the law of the ancestor rank
at $s$ of rank $i$ at $t$. Rank one is the rightmost particle. Order newborn
duplicates by an independent fair choice. Put
\[
 \Delta(K)=\max_{i,j}\frac12\sum_l|K_{il}-K_{jl}|.
\]
In the coupling used below for transport, at positive deterministic
times the derivative along an initial interpolation follows the
ancestral line almost surely at each interior parameter. Thus $\Delta$ bounds
the difference between two conditional mean derivatives for initial
perturbations in $[0,1]$.

\begin{theorem}[Uniform loss of ancestral information]\label{forget}
There exists $\rho<1$ such that for all sufficiently large $N$, every
initial configuration and every integer $j\ge1$,
\[
 \E\Delta(K_{jS,0})\le \rho^j.
\]
In fact, for every fixed $v>0$,
\begin{equation}\label{instant}
 \lim_{N\to\infty}\sup_{\rm starts}\E\Delta(K_{vS,0})=0.
\end{equation}
In particular the bound is uniform over pairs of ranks chosen after
viewing all the ranked paths.
\end{theorem}

\begin{proof}
We first prove the conditional composition and ordering properties.
Fix a finite horizon. The splits can be generated by a rate $N/2$ clock
and independent uniform choices of the splitting rank. Condition on
this schedule. Between splits use independent Brownian increments from
the ranks at the start of the segment. At a split, duplicate the parent
rank and delete the last rank. The resulting backward rank map is
nondecreasing, including when the last rank splits.

Insert finitely many cuts, including the split times. The law of each
piece factors into the law of its ranked path and the conditional law
of its name assignment given that path. The next piece starts from the
ranked endpoint and uses fresh increments. Multiplying these conditional
laws shows that, given the complete ranked history, the hidden maps of
the pieces are independent. Their one-lineage matrices therefore
multiply. The same assertion holds simultaneously for a countable family
of such cuts. The cuts can depend on the split schedule and on independent
auxiliary randomness. This statement does not assert independence of two
lineages within one piece.

We next prove the ordered-minor property without discarding approximate
matchings. On a Brownian segment starting at a positive time, there is
almost surely no triple collision. For three particles, the two
differences form a nonsingular linear transform of a standard planar
Brownian motion. For that standard motion, started at radius $r>0$, the
probability of hitting radius $\varepsilon$ before radius $R$ is
$\log(R/r)/\log(R/\varepsilon)$. Send $\varepsilon$ to zero and then
$R$ to infinity. Split endpoints have at most a double tie almost surely.
Thus, on each compact segment, the minimum span of three consecutive
ranks is positive. For $N=2$ no triple condition is needed.

Include the segment endpoints and all dyadic subdivisions in a countable
family of cuts. By uniform continuity, on every sufficiently fine
subdivision, the gaps that vanish in any one cell form disjoint adjacent
pairs. Otherwise two adjacent gaps would vanish in that cell and a
triple span would be arbitrarily small. The gaps that touch zero are
observable from the ranked path. On such a cell, continuity prevents
exchange across every other gap. To avoid selecting a stopping time
with future information, fix two adjacent starting ranks in advance.
Swap the increments of their two particles after their first meeting
in the cell, doing nothing if they never meet there.
The strong Markov property preserves the law, the ranked path, and the
other pairs' terminal assignments. On the observable event that the
touching gaps are disjoint and include this gap, the two particles
stay in these two ranks as a set. They meet and their terminal
assignments reverse. The Brownian endpoint before any split has
distinct positions almost surely.
This also applies to a pair tied at the cell's initial endpoint. Invariance
under each separate swap gives independent fair assignments for the
disjoint pairs conditional on the ranked cell. Singleton assignments are
fixed. These identities hold for all deterministic cells on one
full-measure set, before the sufficiently fine subdivision is selected.

The conditional one-lineage matrix of such a cell is block diagonal,
with singleton blocks and blocks whose four entries are $1/2$. Every
two-by-two ordered minor is nonnegative. The same holds for a split map.
Cauchy--Binet proves the property for their product and hence for every
segment beginning at a positive time. Initial ties of any multiplicity
need only be handled by a stochastic matrix before the first positive
cut. We use ordered minors only after a positive cut. If $p$ and $q$
are two rows of such a matrix with $p$ above $q$, then
$p_iq_j\ge p_jq_i$ for $i<j$. Cross multiplication shows, also in the
presence of zeros, that $p_i-q_i$ cannot be strictly negative before it
is strictly positive. Their total variation distance is therefore the
largest difference on a prefix of ranks. The probability of ancestry in
an upper rank prefix is nonincreasing down the current ranks.

We now prove a short-block estimate. Put
\[
 \delta=(\log L)^{-4},\qquad a=\delta S,\qquad
 r_-=\frac{\sqrt\delta}{100},\quad
 r_+=\frac{\delta^{1/3}}{100},\quad \epsilon=\delta^2.
\]
In particular $L^2=o(a)$ and $L^{5/2}=o(a)$. We prove the stronger
shrinking-block estimate
\[
 \sup_{\rm starts}\E\Delta(K_{5a,0})\le1-c\sqrt\delta
 \quad\text{for all sufficiently large }N.
\]
The scale matters. Each block saves only order $\sqrt\delta$, but
there are order $1/\delta$ blocks per unit of scaled time. Their
product will absorb even the cost of a spatial diameter of order $L$.

Choose the entry time $\sigma$ from the finite independent list in Lemma
\ref{entry}. On entry recenter at the current $B$ and measure subsequent
times from $\sigma$. Entry fails with probability $o(1)$, uniformly in the
starting configuration after averaging over the independent index. Do
not require this estimate for each index. Choose fixed $H$ and then
$K>2H+C_R+1$. Lemmas \ref{up}--\ref{down} and the regular-start part of
Lemma \ref{smooth}, applied with horizon $S$ from $\sigma$, make the combined
probability of entry failure, $|B|>H$, $m>K$, or smoothing failure less
than a prescribed small constant. Here $4a\le S$ for large $N$. All
subsequent mean and martingale estimates stop at the first exit from
$|B|\le H$, $m\le K$. The stopped driving martingales include their
stopping jumps. We discard failed paths only after taking expectations.
We never condition a martingale on survival.

We first obtain central mass and an upper mass bound from the full
population. Set $\ell=L+H+4$ and take a smooth cutoff $\chi$ that is
zero below $K+1$ and one above $K+2$. Define
\[
 W_n(u)=L^{-2}\left\langle\nu_u,
       \chi\sin(n\pi\,\cdot/\ell)\right\rangle.
\]
Deletion does not affect this test before the stop. Its linear drift is
$-((n\pi/\ell)^2-k^2)W_n/2$, and the cutoff drift is bounded by
$Cn/S$. Indeed the tilted mass in the fixed cutoff region is bounded,
and the sine and its derivative there are $O(n/L)$. The coordinate
weight gives $|W_n|\le Cn$. It also gives $W_1\ge c$ at time $L^2$ on
the surviving event, except with probability $o(1)$. For the last claim,
$\sum q(X_i)\ge e^{-2H}$ on $|B|\le H$; the clipped sine is dominated
by a constant multiple of the first sine on $(0,\ell)$, apart from the
constant term in $q$ and the cutoff region. Their contribution is
$O(H_N+L^{-3})$, and \eqref{mean} gives
$\E[\one_{\{L^2<\tau\}}H_N(L^2)]=O(L^{-1})$.

For $u\ge L^2$, \eqref{brack} and \eqref{mean} bound the expected
pre-stop bracket rate of $W_n$ by $Cn^2/S$. In detail, at distance $z$
below $\ell$ the normalized sine and its derivative are bounded by
$Cn(1+z)/L^3$. Summing the unit-bin bound gives
\[
 \frac{Cn^2e^{\mu\ell}}{NL^6}
 \sum_{j\ge0}(1+j)^3e^{-\mu j}\le\frac{Cn^2}{S}.
\]
Below a fixed fraction of $L$ the coordinate bound and the exponential
weight give a smaller contribution. Over $[L^2,4a]$ the forcing costs
$Cn\delta$. Doob's inequality and integration by parts against the
monotone exponential propagator bound the expected supremum of the
stochastic convolution by $Cn\sqrt\delta$. The first mode has bounded
growth, while modes $n\ge2$ decay at rate at least $cn^2/L^2$.

Test at $2a$ against a fixed smooth nonzero bump taking values in $[0,1]$ and supported
in $(1/4,1/2)$ after scaling space by $L$. Its first sine coefficient
is bounded below and $\sum n|a_n|<\infty$ uniformly in $N$. The higher
initial modes cost $O(e^{-c\delta L})$. The forcing and noise tend to
zero. Hence the normalized tilted mass on this central bump exceeds a
fixed $c_0>0$, apart from an $o(1)$ error on surviving paths. Split the
ranks at the first prefix containing half this mass. The largest single
normalized contribution is at most $e^{\mu L/2}/(NL^2)=o(1)$, so each
side receives at least $c_0/3$. Use a fixed threshold on failure and give
the two groups different inherited colours.

Fix a smooth nonzero $0\le\psi\le1$ supported in $(1/3,2/3)$. Consider
the tests $g(x)=\psi(x/r_-)$, $\psi((1-x)/r_+)$ and
$\psi(x/\epsilon)$. Write $r$ for the width of the test. We prove that,
with total probability at least $3/4$ after including all requirements
below, both colours satisfy throughout $[3a,4a]$
\begin{equation}\label{both}
 L^{-2}\langle\nu_i,g(\cdot/L)\rangle\ge cr^2.
\end{equation}
Start at $2a$ with the central particles of each colour, and kill their
descendant trees at first exit from $(K,L-D)$, where
$D=(\log L)^2$. Before the stop these are literal subtrees. Put
$J=L-D-K$ and
\[
 V_n=L^{-2}\left\langle\nu_i^{\rm kill},
       \sin(n\pi(\cdot-K)/J)\right\rangle,
 \qquad \lambda_n=\frac{(n\pi/J)^2-k^2}{2}.
\]
The drift is $-\lambda_nV_n$. There is no boundary jump because the
sine vanishes at the killing boundaries. For large $N$, $\lambda_1>0$.
The first mode at $2a$ is at least a fixed positive constant for each
colour, since the first sine is bounded below on the central support.
The coordinate weight bounds all initial $|V_n|$ by a fixed constant.

The expected pre-stop bracket over an interval of length at most $2a$
is bounded by
\begin{equation}\label{mn}
 C_{H,K}n^2(1+D)e^{-\mu D}.
\end{equation}
To see this, use the full population to dominate the killed trees and
apply \eqref{mean} at elapsed times at least $L^2$ after entry. At
$y=L-D-z$, the normalized sine and its derivative are at most
$Cn(1+z)/L^3$. The unit-bin mean is $O(1+D+z)$. Summation gives
$\sum_{z\ge0}(1+z)^2(1+D+z)e^{-\mu z}=O(1+D)$, and $S$ cancels
the remaining factor $L^{-3}$. This calculation uses the pre-stop
indicator, not a conditional distribution given survival.

For each test the sine coefficients on $(K,L-D)$ satisfy
\[
 |a_n|\le Cr(1+nr)^{-4},\qquad cr^2\le a_1\le Cr^2.
\]
The support remains inside the interval because $D+K=o(rL)$ even for
$r=\epsilon$. The first inequality follows from support length and four
integrations by parts. The second follows from the linear behavior of
the first sine at the relevant endpoint. On $[3a,4a]$ the higher initial
modes, divided by $r^2$, cost at most $Ce^{-c\delta L}/r^3=o(1)$.
Moreover $2a\lambda_1=O(\delta(D+K))=o(1)$. Multiply by
$e^{\lambda_1(u-2a)}$ and integrate by parts in each stochastic
convolution. Doob's inequality, \eqref{mn}, and
$\sum n|a_n|\le C/r$ bound the expected supremum of the noise divided
by $r^2$ by
\[
 C\frac{\sqrt{1+D}e^{-\mu D/2}}{r^3}=o(1).
\]
The bound is uniform over the three widths. It proves \eqref{both} for
both colours, with additional failure $o(1)$.

We also need observable upper bounds for the first two tests. For the
lower test, integration by parts in $\nu=\mu U-\partial_xU$ and the
smoothing estimate give $L^{-2}\langle\nu,g(\cdot/L)\rangle\le Cr_-^2$.
For the upper test, expand on $(0,\ell)$ using the full modes $W_n$.
The first coefficient is $O(r_+^2)$, and the higher modes after time $a$
cost $O(e^{-c\delta L}/r_+)$. The cutoff and stochastic errors have
expected supremum at most $C(\delta+\sqrt\delta)/r_+$ by the bounds
above and $\sum n|a_n|\le C/r_+$. Thus, by Markov's inequality, the
upper test is at most $C\delta^{1/6}L^2$ throughout $[3a,4a]$, with
an arbitrarily small prescribed fixed failure probability by increasing
$C$. Fix that constant before taking $N$ large.

We next show that every ancestral path reaching $4a$ visits
$(r_-L,(1-r_+)L)$ during $[3a,4a]$, with an additional $o(1)$ failure
on the preceding event. The third test gives at each time in that
interval at least $N e^{-2\epsilon L}$ particles above zero. Indeed its
lower mass bound gives at least $c\epsilon^2L^2N e^{-\epsilon L}$
particles there, which is larger for large $L$.

Let $h=10\epsilon L$. At every integer $j\in[3a,4a]$, extend all $N$
particles as independent free trees until $j+h+3$, coupling selection
by pruning. A deleted tree never reenters. The expected number of free
paths is $Ne^{(h+3)/2}$. Reflection and the first-moment bound give
\[
 \Prob\{\text{some path oscillates by more than }r_-L/3\}
 \le4N\exp\left((h+3)/2-\frac{r_-^2L^2}{128(h+3)}\right).
\]
The deterministic drift is included in this bound for large $L$.
The exponent dominates $\log N$ because $r_-^2/\epsilon\to\infty$.
The independent geometric family sizes from the positive particles have
mean total at least $Ne^{3\epsilon L}$ and relative variance at most
$e^{2\epsilon L}/N$. Thus their total exceeds $N$ at $j+h$, apart from
probability at most $4e^{2\epsilon L}/N$. These bounds hold given the
state at $j$, whenever its positive count is sufficient. Summing over
$O(S)$ integer starts still gives $o(1)$. These extensions need not
be independent across starts. For each start retain the actual selected
paths and supply fresh free trees at deletions.

On the complementary event a descendant of a positive particle is
deleted by $j+h$. At that deletion the minimum is above $-r_-L/3$.
Every later surviving line descends from a particle present at deletion,
and the oscillation bound keeps it above $-r_-L$ until $j+h+3$. Taking
$j=\lfloor t-h\rfloor$ covers every $t$ in the final half of $[3a,4a]$.

A line that avoids the open middle during that half-interval must stay
in one of the closed strips $[-r_-L,r_-L]$ or
$[(1-r_+)L,L+H+1]$. The lower strip has at most $N$ founders. The
upper strip has at most $e^{2r_+L}$ founders, since $B\le H$ and the
$q$-weight of each such particle bounds their number. Enlarge the
strips by a negligible amount to handle closed endpoints. A free tree
started in a strip of width $w$ has at most
\[
 C\exp\left(w+\frac{k^2-\pi^2/w^2}{2}v\right)
\]
expected descendants confined there for time $v=a/2$. This follows by
conjugating the drifted Dirichlet heat kernel and integrating its sine
series, using $v/w^2\to\infty$. Here $w\le2rL+O(1)$. The negative
exponent dominates the logarithm of the founder count and the drift
cost: $\delta/r_-^2=10^4$ and $\delta/r_+^3=10^6$. The remaining
exponents are at most $-cL$ and $-c\delta^{1/3}L$, respectively.
Apply this estimate at the midpoint without conditioning on the later
minimum bound. Markov's inequality proves the visit assertion.

Choose the fixed localization and upper-test constants so that the
combined good event $G$ has probability at least $3/4$ for large $N$.
Condition on the independent entry index and the entire ranked history.
At least half these histories have conditional probability of $G$ at
least $1/2$. On such a history the total upper bounds hold, since they
are observable. At every rational time in $[3a,4a]$, the conditional
expected mass of each colour in each test is at least half its lower
bound on $G$. The upper-group probability is monotone down the ranks.
In detail, let $w_j$ be the observed nonnegative weights in the lower
test and $p_j$ the upper-group probability at the cut. For a middle
rank $i$, every positive weight has $j>i$. Hence
\[
 p_i\sum_j w_j\ge\sum_j w_jp_j\ge c r_-^2L^2,
 \qquad \sum_jw_j\le C r_-^2L^2.
\]
This bounds $p_i$ away from zero. For the upper test all positive
weights have $j<i$. Applying the same argument to $1-p_j$ gives a lower bound
$cr_+^2/\delta^{1/6}=c\sqrt\delta$ for the other colour there. The
assertions hold simultaneously at the countably many cuts.

For a terminal rank, trace its conditional backward chain on increasing
finite sets of these rational cuts, and stop at its first middle visit.
On $G$ continuity of the ancestral position gives a visit at a rational
cut. Thus the conditional probability of a visit tends to at least
$1/2$. At the finite stopping index, conditional composition gives the
row from that cut back to $2a$. We do not condition the chain transition
on $G$. Each terminal row consequently gives mass at least
$c\sqrt\delta$ to each side of the threshold at $2a$.
For a prefix inside the upper group, the larger of two row probabilities
is at most $1-c\sqrt\delta$. For a longer prefix, the smaller is at
least $c\sqrt\delta$. The prefix identity for ordered minors therefore
gives
\[
 \Delta(K_{\sigma+4a,\sigma+2a})\le1-c\sqrt\delta
\]
on at least half the histories.

It remains to relate this random interior segment to the fixed endpoint.
For every index in the finite independent list, $\sigma+4a\le5a$ for large
$N$. On a common full-measure set conditional composition gives
\[
 \Delta(K_{5a,0})\le\Delta(K_{\sigma+4a,\sigma+2a}).
\]
Both padding matrices are stochastic. The full-block conditional matrix
does not change when the independent index is disclosed. Average first
over the index and then over the process. This proves the shrinking-block
estimate. No estimate for the unused terminal time is required.

For stochastic matrices, $\Delta(PQ)\le\Delta(P)\Delta(Q)$. Indeed
$\Delta(P)$ is the largest oscillation of $Pf$ over $0\le f\le1$.
Apply this to $Qf$, subtract its minimum and divide by its oscillation,
with the constant case immediate. For duration $vS$, partition into
$m=\lfloor v/(5\delta)\rfloor$ deterministic blocks and a remainder.
Each block diameter depends on its ranked segment. Conditional on the
past at its left endpoint, the shrinking-block estimate holds for every
starting configuration. Integrating the last factor first and repeating gives
\[
 \sup_{\rm starts}\E\Delta(K_{vS,0})
 \le(1-c\sqrt\delta)^{\lfloor v/(5\delta)\rfloor}.
\]
This tends to zero for each fixed $v>0$. For integer $j\ge1$, one
threshold on $N$ gives the bound $\rho^j$ with, for example,
$\rho=1/2$. The bound is pointwise in the selected pair after the
history is observed. This proves the theorem.
\end{proof}

\subsection{The time to a common ancestor}\label{pair}
Equal posterior marginals alone do not imply a merger. We use independent
colours to bound actual distinct ancestors.

\begin{prop}\label{pairprop}
Let $R_{t,s}$ be the largest, over all pairs of different ranks at $t$,
of the conditional probability given the ranked history that their
ancestors at $s$ differ. Uniformly over starting configurations,
for all large $N$ and integers $j\ge1$,
\[
 \E R_{jS,0}\le C e^{-cj}.
\]
In gap equilibrium a fixed uniform sample has joint convergence of all
moments of its pairwise ancestral times divided by $S$ to the moments
of the coalescent in Theorem \ref{joint}.
\end{prop}

\begin{proof}
Use scaled times in this proof. Give independent fair bits to the ranks
at time 1. At time 2 draw one uniform particle independently and call
its bit the reference bit. Let $P$ and $Q$ be the fractions of ones at
times 2 and 3. By the marked transition law in Section \ref{marked},
uniformly over initial states after the wait, their limits satisfy
$\E[Q\mid P]=P$ and $2\E[P(1-P)]=e^{-\pi^2}/2$. These identities are
the degree-one and two-draw equations. Indeed, the limiting fraction
starts at $1/2$ and is a martingale. A mark of fraction $p$ at state
$x$ sends the fraction to $(1-p)x+pI$, with $I$ Bernoulli of mean $x$.
Thus the conditional mean of $x(1-x)$ after the mark is
$(1-p^2)x(1-x)$. The decay rate is
$\int_0^1 p^2\pi^2p^{-2}\,dp=\pi^2$.
Given the two bit populations,
independent uniform draws disagree with probability $P(1-Q)+(1-P)Q$.
Its limiting expectation is $2\E[P(1-P)]$. Therefore the probability that
the reference bit differs from the bit of an independent uniform
particle at time 3 tends to $e^{-\pi^2}/2$. Uniformity means that the
same limit holds along every sequence of initial configurations.

Select the pair attaining $R_{3,0}$ by a fixed rule from the ranked
history, before inspecting the bits or assignments. Conditional on
the history and all assignments, distinct ancestors at time 1 have
different bits with probability $1/2$. Survival back to time 0 implies
distinct ancestors at time 1. Hence $\E R_{3,0}$ is at most twice the
probability that the selected terminal bits differ.

Now retain the ranked history and the reference draw, but condition on
assignments and bits only through time 2. By segment independence the
last interval still has backward kernel $K_{3,2}$. For either selected
rank, its conditional chance of
having the nonreference bit is at most the conditional expectation of
the fraction of nonreference bits at time 3 plus $\Delta(K_{3,2})$.
This compares a row with the uniform average of all rows. A union bound
therefore gives
\[
 \E R_{3,0}\le
 4\Prob\{\text{reference and uniform terminal bits differ}\}
 +4\E\Delta(K_{3,2}).
\]
The first term tends uniformly to $2e^{-\pi^2}$ and the second tends
uniformly to zero by \eqref{instant}. Thus for all large $N$ the
left side is at most $1/2$.

Given ranked segments, the backward transitions of an ordered pair,
killed when the two ancestors merge, compose by the same conditional
independence used above. Their maximum row sums are submultiplicative.
At each deterministic cut the expectation of the next three-block
maximum is at most $1/2$ for every initial state. Integrating successively
gives $\E R_{jS,0}\le2^{-\lfloor j/3\rfloor}$, which proves the first
assertion with fixed positive $C,c$.

Extend the stationary gap process and its reproduction assignments to
negative times by consistency of stationary finite intervals. For a
sample of fixed size $n$, the probability that some pair still has
distinct ancestors after $j$ blocks is at most
$\binom n2 2^{-\lfloor j/3\rfloor}$. This gives uniform integrability
of every fixed power of the maximum pair time. The finite-horizon
convergence in Theorem \ref{joint} gives convergence of censored pair
times. Remove the censoring with this tail bound. Products of fixed
powers are dominated by a power of the maximum, so all mixed moments
converge as stated.
In particular $\E T_2/S\to1/\pi^2$, the mean of the limiting
exponential time for a pair. Theorem~\ref{transport} gives
$S D_N\to\pi^4/3$. Multiplying gives $D_N\E T_2\to\pi^2/3$.
\end{proof}

In particular, for the time $T_n$ back to the common ancestor of a
uniform sample of $n$ in equilibrium,
\begin{equation}\label{physratio}
 \frac{\E T_2}{S}\to\frac{1}{\pi^2},\qquad
 \frac{\E T_3}{\E T_2}\to\frac54,\qquad
 \frac{\E T_4}{\E T_2}\to\frac{25}{18}.
\end{equation}
Stone \cite{stonegene} also states both ratios. His companion
file \cite{stonetail} uses the uniform pair tail to pass to means.
In units of the limiting mean pair time the total merger rate with $b$
blocks is $b-1$, and the rate of a merger of size $j$ is
$b/[j(j-1)]$. Write $t_b$ for the limiting mean in these units.
Conditioning on the first merger gives $t_1=0$, $t_2=1$ and
\[
 t_b=\frac{1}{b-1}\left(1+\sum_{j=2}^b\frac{b}{j(j-1)}t_{b-j+1}\right).
\]
Thus $t_3=1/2+(3/2)/2=5/4$ and
$t_4=1/3+(2(5/4)+(2/3)\cdot1)/3=25/18$.
Together with Theorem \ref{transport}, this gives the displacement and
ancestry relation
\[
 D_N\,\E T_2\longrightarrow\frac{\pi^2}{3},
\]
proposed in \cite[arXiv v1, (25) and (95)]{bdgene}, with variance per unit time as the diffusion
convention.

\section{Predicting ancestry from the median}\label{postproof}

We prove Theorem \ref{posterior} in scaled time, after any initial
wait in the joint regime. Append independent uniform labels from
$\{1,\ldots,n\}$ to each particle's inherited colour at each of the
$k$ observation times strictly before $T$. Initially there is one
colour. At $T$ the sample partition is deterministic. We first predict
a specified word of $n$ terminal colours. Two issues arise. The observer
knows the sampled ranks, and the median reveals a jump size but not the
colour of its parent.

\subsection{Disclosing the sampled ranks}
For a step $[s,t]$ without an interior label assignment let $P_s,P_t$
be the population frequencies after any assignment at $s$ and before
any assignment at $t$. Write $\mathcal C_s$ for the entire ranked
history $\HH$ through $T$ together with all assignments of names and
labels through $s$. For every fixed step of positive length,
\begin{equation}\label{condmean}
 \E\max_j\left|\Prob\{j\text{ at }t\text{ carries }i\mid
 \mathcal C_s\}-P_s(i)\right|\longrightarrow0 .
\end{equation}
Indeed, for $0<b<t-s$, every row back to $s$ is a mixture of rows
from $s+b$ back to $s$. On the set of ranks carrying $i$ at $s$,
their uniform average gives $\E[P_{s+b}(i)\mid\mathcal C_s]$.
Thus the left side of \eqref{condmean} is at most
\[
 \E\Delta(K_{s+b,s})+\E|P_{s+b}(i)-P_s(i)|.
\]
Conditional Jensen gives the second term. This removes the future
ranked history before we use the marked transition law. The first
term tends to zero by Theorem \ref{forget} for each fixed $b$.
To use Section \ref{marked}, note that at a positive step endpoint
the profile identifies empirical and projection frequencies up to
$o_P(1)$. Appending a label preserves this agreement: conditional
variances are bounded by $1/N$ for empirical frequencies and by the
largest normalized weight for projections. At time zero the old
vector has just one entry, so no initial coloured profile is needed.
Apply the transition before conditioning on future ranks, with $b$
fixed. The limiting second moment of
$P_{s+b}(i)-P_s(i)$ is
\[
 (1-e^{-\pi^2 b})\E[x_i(1-x_i)],
\]
where $x$ is the limiting starting vector. Indeed a single draw has
mean $x_i$, and two draws request one common colour with probability
$1-e^{-\pi^2 b}$. Send $b$ to zero. This proves \eqref{condmean} and
in particular $\E[P_t-P_s\mid\mathcal C_s]\to0$ in $L^1$.

Choose $b>0$ so that the final interval $[T-b,T]$ contains no
assignment. Condition on $\mathcal C=\mathcal C_{T-b}$. Let $X_j$
indicate colour $i$ at terminal rank $j$, write $m_j=\E[X_j\mid
\mathcal C]$, and let $d_{jl}$ be the conditional probability of
a common ancestor at $T-b$. Then
\[
 \E[X_j X_l\mid\mathcal C]\le m_j m_l+d_{jl}.
\]
Start from the known assignment and propagate this inequality forward
on the disjoint-pair cells in the proof of Theorem \ref{forget}.
For two members of an exchange pair the joint product and $d_{jl}$
do not change. An exchange with probability $q$ increases the product
of means by $q(1-q)(m_j-m_l)^2$. For distinct pairs all three terms
use the same independent mixtures. Duplication and deletion select
the inequality for the two parents, or give $d_{jl}=1$ for a common
parent. This last bound also covers the diagonal.

Take two independent copies conditional on $\mathcal C$. Let $Z_i$
be the fraction of ranks carrying $i$ in both. Squaring the preceding
bound and using $0\le m_j,d_{jl}\le1$ gives
\[
 \E[Z_i\mid\mathcal C]=N^{-1}\sum_j m_j^2,\qquad
 \V(Z_i\mid\mathcal C)\le 3N^{-2}\sum_{j,l}d_{jl}.
\]
The expected upper bound tends to $3(1-e^{-\pi^2 b})$ by Theorem
\ref{joint}, since the diagonal costs at most $3/N$. Thus by
\eqref{condmean}, $Z_i-P_{T-b}(i)^2$ tends to zero in $L^1$ as
$N\to\infty$ and then $b\downarrow0$.

For the word $(i_1,\ldots,i_n)$ put $f(x)=\prod_l x_{i_l}$.
Let $R$ be its probability given $\mathcal C,J$. Averaging $R$ and
$R^2$ over $J$ gives the conditional expectations given $\mathcal C$
of $f(P_T)$ and $f(Z)$, respectively, up to $\binom n2/N$. Indeed
the two copies share the sampled ranks, and this error bounds repeats
in independent draws. These expectations differ from $a=f(P_{T-b})$
and $a^2$ by terms tending to zero in $L^1$ in the same limits.
Here we used the frequency second moment above for the last interval.
Expand $\E(R-a)^2$ to see that it tends to zero. Project onto
$(\HH,J)$ and replace $a$ by $f(P_T)$ with the same limiting error.
Since $J$ is independent of the assignments and history, the word
probability given $(\HH,J)$ differs from $\E[f(P_T)\mid\HH]$ by
$o(1)$ in $L^1$. Neither expression now depends on $b$.

\subsection{The short-time jump law}
Write $\nu$ for the image of $\pi^2\dd r/r^2$ under $w=\log(1+r)$.
Put $p(w)=1-e^{-w}$ and $v_i(x,w)=x+p(w)(e_i-x)$ for $w>0$.
Let $(y,z)$ be the displacement and terminal frequencies in the
limiting marked transition of duration $u$ from $x$. A single jump
places $z$ at one of the vertices $v_i(x,y)$. To measure deviations
from this description, weight the transition by its squared change:
\[
 H_x(y,z)=|z-x|^2+1-e^{-y^2},\qquad
 \lambda_{u,x}=u^{-1}H_x\,\calL_x(y,z).
\]
As $u\downarrow0$ and $x\to x_0$, these finite measures converge
weakly to
\begin{equation}\label{weightedjump}
 \nu(\dd w)\sum_i (x_0)_i H_{x_0}(w,v_i(x_0,w))
       \delta_{v_i(x_0,w)}(\dd z).
\end{equation}

Test against $e^{i\theta y}g(z)$ for a polynomial $g$. For the
weight $|z-x|^2$ differentiate the matrix semigroup in \eqref{matrix}
at time zero with polynomial $|z-x|^2g(z)$. For the other weight
write $e^{-y^2}=\E e^{iGy}$ with $G$ normal of variance two and mean
zero. Subtract the tests at frequencies $\theta$ and $\theta+G$.
Their initial values cancel. On each fixed degree space the generator
at frequency $\xi$ has norm at most $C(1+\xi^2)$ in the supremum
norm on the simplex. Indeed the averaged linear frequency change
in $z$ vanishes since $\sum_i x_i(v_i-x)=0$. The remaining terms
near zero are bounded by $C(1+\xi^2)w^2$ by Taylor's formula and
equivalence of polynomial norms on this space. At infinity use
$C(1+|\xi|w)$. The semigroup contracts that norm by its probability
representation. Integrating its derivative gives the same generator
bound on the difference quotient after subtraction of the initial
value. This permits Gaussian averaging, also for moving $x$.

Both weights and their first derivatives vanish at $(0,x)$. Only
the jump term survives, giving exactly \eqref{weightedjump}. Its
mass is finite since the weight is $O(w^2)$ at zero. These tests
include total mass. They imply tightness in $y$: average
$1-\cos(\theta y)$ over $|\theta|\le d$ to dominate $1/2$ on
$|y|\ge2/d$, then send $d$ to zero using the limiting transform.
The simplex is compact. Fourier uniqueness and polynomial density
identify every subsequential limit.

\subsection{Replacing one step}
Fix a median grid and threshold $\eta>0$. Process the steps backwards
from $f$. At each step the current polynomial $g$ is a nonnegative
combination of draw monomials of degree at most $n$, with coefficient
sum at most one. For the observed centered median increment $y$ use
\[
 U_y g(x)=\begin{cases}
 g(x),&y\le\eta,\\
 \sum_i x_i g(v_i(x,y)),&y>\eta .
 \end{cases}
\]
Use the polynomial representative from the common-parent expansion in
Section \ref{marked}, rather than expanding the formula off the simplex.
For each monomial, a marked subset gives at most one surviving monomial.
Its coefficient is the probability of that subset. The empty subset
retains the original monomial since $\sum_i x_i=1$. Thus the degree
and the coefficient sum do not increase. At a label assignment substitute $x_c/n$ for
each new coordinate $(c,h)$. This preserves the class too. Actual
frequencies differ from this substitution by $O(N^{-1/2})$ per
coordinate in mean by conditional variance. The class has uniformly
bounded first and second derivatives on the simplex, independent of
the number of steps. Thus these finitely many substitutions cost
$o(1)$ in mean for a fixed grid.

For a step with $x=P_s,z=P_t$ write
\[
 g(z)=U_y g(x)+B\cdot(z-x)+E .
\]
For $y\le\eta$ use $B=\nabla g(x)$, so $|E|\le C|z-x|^2$.
For $y>\eta$ put
\[
 B_i=\frac{g(v_i(x,y))-g(v_1(x,y))}{p(y)}.
\]
This is bounded uniformly since the vertex distances are at most
$\sqrt2 p(y)$. Indeed,
\[
 B\cdot(v_j-x)=p(y)\bigl(B_j-\textstyle\sum_i x_iB_i\bigr)
 =g(v_j)-U_y g(x).
\]
The affine expression therefore agrees with $g$ at every vertex,
so $|E|\le C\min_i|z-v_i(x,y)|$. Even though $g$ depends on later
increments, $B$ is $\mathcal C_s$-measurable. Thus
\[
 \E|\E[B\cdot(z-x)\mid\HH]|\le C\E|\E[P_t-P_s\mid\mathcal C_s]|=o(1)
\]
by \eqref{condmean}. No estimate on the absolute frequency change
itself is needed here.

For the two remainder bounds pass first to the marked limit on the
fixed grid. We pass only the bounds, not the random polynomial, to
this limit. Each bound depends only on $(x,y,z)$. Given the limiting
starting frequencies $x$, the pair $(y,z)$ has the marked transition
law by Section \ref{marked}. The limiting displacement has no atom: condition on at
least one jump in a finite band of continuous heights, then enlarge
the band until the empty probability tends to zero. Thus the threshold
does not affect convergence. In the limit divide each bound by $H_x$
and apply \eqref{weightedjump}, adjoining $x$ as a deterministic
coordinate. Above $\eta$ the ratio is bounded for fixed $\eta$ and
vanishes on the jump vertices. Below the threshold the ratio is
bounded by $C$ and its only additional possible discontinuity is
$(0,x)$, a null point of the limit. Both ratios therefore integrate
to their limiting values against the weighted measures. Uniformly
over starting frequencies the upper limit of the expected absolute
remainder bound divided by $u=t-s$ is at most
\[
 2C\int_{(0,\eta]}p(w)^2\nu(\dd w)=2C\pi^2(1-e^{-\eta}),
\]
since $|e_i-x|^2\le2$. Uniformity follows by taking a convergent
subsequence of starting vectors in any proposed violation.

\subsection{Recovering partitions}
Telescope the conditional expectations backwards. Each step compares
the current polynomial evaluated at the terminal frequencies with its
update at the starting frequencies. The bounds above do not depend
on its random coefficients. The final evaluation at the single initial
colour gives exactly the word probability for the decoder with
independent labels. First let $N\to\infty$ on each fixed grid. This
removes the conditional linear terms and label substitution errors
without requiring a rate. For each $\epsilon>0$, the uniform remainder
estimate bounds the limiting cost on any sufficiently short step by
\[
 (t-s)\big[2C\pi^2(1-e^{-\eta})+\epsilon\big].
\]
The length cutoff works for all steps since there are only $k+1$
possible colour spaces. Thus even for unequal subdivisions, after
letting the mesh and then $\epsilon$ tend to zero,
the upper limit of the mean absolute error per word is at most
$2C\pi^2 T(1-e^{-\eta})$, since the interval lengths sum to $T$.

Sum over words for each equality pattern. Both the true and decoded
partition laws give their corresponding pattern laws by right
multiplication by $K^{\otimes k}$, with the label matrix of Section
\ref{marked}. Indeed the auxiliary labels remain independent given
the unlabelled tree, history and sampled ranks. Invert this matrix.
With the maximum absolute row sum norm the upper limit of the expected
total variation error is at most
\[
 n^{kn}\|K^{-1}\|_\infty^k C\pi^2 T(1-e^{-\eta}).
\]
This proves \eqref{decoder}. Projection onto the median history costs
at most another copy of the error by conditional Jensen, proving
\eqref{suff}.

For two lines the decoder multiplies $1-p(y)^2$ over detected steps.
At fixed grid its law converges by Theorem \ref{joint} and absence
of threshold atoms. Almost surely the limiting path has finitely many
jumps above $\eta$ and none equal to $\eta$. On shrinking grids the
increments containing these jumps tend to their heights, counting a
jump at the right endpoint. Any extra detections have a subsequence
whose endpoints approach a common time. By the one-sided limits a
further subsequence has increment tending to zero or to a jump of
size at least $\eta$. The latter requires straddling a listed jump,
which excludes an extra detection. Finally the expected sum of the
omitted $p^2$ is $\pi^2 T(1-e^{-\eta})$. This bounds the product
error by telescoping. Testing bounded Lipschitz functions and using
\eqref{decoder} proves the asserted posterior limit.

\section{Taking the long-time limit first}

We prove Theorem \ref{transport}. An initial shift of one particle
affects future positions through its descendants. The effect on an
increment is a difference of two such responses. Thus the diameter
of the ancestral kernel controls the sensitivity of future increments.
We first estimate the cost of changing the initial configuration.

\subsection{The stationary diameter}
Berestycki and Tough \cite[Theorem 1.1]{bt} proved exponential mixing
of the gaps for fixed $N$, with a unique invariant law $\pi_N$.
They also identified the limiting stationary empirical profile as
$N\to\infty$ \cite[Theorems 1.2 and 1.4]{bt}. The fixed-$N$ mixing
bound alone gives no uniform time scale for ancestry.
We recall a coupling proof of the fixed-$N$ bound. First,
require no splits for one time unit, a displacement in $[5,6]$ for
the initial leader and displacements in $[-1,0]$ for all others.
Break initial ties by rank. During the next unit require exactly $N$
free leaves from this leader, no other splits outside its family, and
all paths within one of their positions at time one. This event has
positive probability independent of the start. For example, condition
on the finite branching trees and keep each Brownian segment within
$1/(2N)$ of its origin during the second unit. Selection removes only
outsiders. In particular, assign the same free trees by initial rank
to two systems, with fresh trees at each two-unit trial. On this event
both final configurations consist of the same leader family up to
translation, whatever the two initial shapes. Thus the
two-unit transition dominates a fixed positive multiple of one gap
law. It contracts total variation strictly, so iteration gives a unique
fixed probability. Every time transition preserves this probability
by commutation. The same argument gives exponential convergence from
every start, with constants depending on $N$.

Write $D$ for the spatial diameter. In laboratory coordinates let $U$
be the largest absolute displacement from a root along any free path
over $4L$ time units. Reflection and the expected number of leaves give
\[
 \Prob(U>z)\le 4N\exp(2L-z^2/(8L)),\qquad \|U\|_p\le C_p L
\]
for fixed $p\ge1$ and large $N$, by integration above $8L$.
Let $F$ mean that the initial leader has at most $N$ free leaves.
The pure birth law is geometric with parameter $e^{-2L}$, as follows
by solving $\partial_t f=(f^2-f)/2$, $f(0,s)=s$, for its generating
function. Thus $\Prob(F)\le Ne^{-2L}$. Off $F$, selection must delete
a member of that family. At the first such deletion the minimum is at
least the initial maximum minus $U$. Each remaining path moves at most
$2U$ thereafter. The final maximum is at most the initial maximum plus
$U$. Hence
\[
 D(4L)\le 4U+{\bf1}_F D(0).
\]
Starting with zero diameter, iteration bounds the $p$-norm at all
multiples of $4L$ by $4\|U\|_p/(1-\Prob(F)^{1/p})$, since each new
forest is independent of the past. Pass to equilibrium with truncated
moments and then remove the truncation. This proves
$\|D\|_{L^p(\pi_N)}\le C_p L$. For any fixed $N$ the same argument
with interval length one and $\Prob(F)<1$ gives bounded moments from
any deterministic start, uniformly in time. Between endpoints the
diameter increases by at most twice the corresponding free maximum.

\subsection{Separating two groups of increments}
Use moving coordinates and set $A_j=B((j+1)S)-B(jS)$. For every
fixed $p\ge1$,
\begin{equation}\label{mom}
 \E_{\pi_N}\sup_{0\le s\le S}|B(s)-B(0)|^p\le C_p .
\end{equation}
Indeed, the independent choice of time in Lemma \ref{entry} preserves
the stationary gap law. Thus regularity at time zero fails with
probability $O(L^{-c})$. Conditional on the initial state, Lemmas
\ref{up} and \ref{down} bound the moment by $C_p$ on regular states
and by $C_p(1+\log L)^p$ otherwise. The latter cost times the failure
probability stays bounded.

Let $X,Z$ be products of altogether $n$ increments in equilibrium,
with repetitions allowed. Suppose $q\ge0$ whole unused blocks separate
the last factor of $X$ in time from the first of $Z$. We claim
\begin{equation}\label{mix}
 |\E XZ-\E X\,\E Z|\le C_n e^{-c_n q}.
\end{equation}
For $q=0$ use \eqref{mom}. For $q\ge1$, reset time at the end of
the earlier group. Let $G(x)$ be the expected later product from a
sorted vector $x$, with $m$ factors in that product. For another
sorted vector $y$ put $w=y-x$, $d=\|w\|_\infty$. The key estimate is
\[
 |G(y)-G(x)|\le C_m d(1+\log L)^{m-1} e^{-c q(\log L)^2}.
\]

Interpolate by $x+\theta w$, $0\le\theta\le1$. Use common split
times and split ranks. Between consecutive splits use common Brownian
paths indexed by rank at the start of the interval. Sorting, duplicating
and deleting the lowest rank preserve the sup norm bound on changes.
At each observation time every position is piecewise affine in $\theta$
with finitely many pieces almost surely. At a fixed parameter, positions
just before splits and at positive deterministic observation times have
no ties almost surely, by the fresh Gaussian increments. Each observed
position therefore has derivative equal to $w$ at its ancestral rank
at time zero. The order of the two newborns is immaterial since they
inherit the same derivative.

The coordinate $B$ is monotone and translation covariant, hence
one-Lipschitz in the sup norm. For $N\ge2$ its gradient almost surely equals
\[
 \partial_i B=\frac{q'(X_i-B)}{\sum_l q'(X_l-B)}.
\]
Indeed, $X_i-B<L$ by $q(L)=2$. On the other corner $X_i=B$,
the equation $\sum_l q(X_l-X_i)=1$ fixes at most one value of
any other coordinate with the rest held fixed. This set has measure
zero by Fubini. The sorted positions have a density at each positive
observation time for each fixed parameter. Thus implicit differentiation
applies, and the positive derivatives of $q$ give a probability vector.
The gradient depends only on the ranked positions. Given the ranked
history, the conditional mean derivative at $t\ge qS$ is consequently
\[
 \nabla B(t) K_{t,qS}K_{qS,0}w .
\]
Here $\nabla B(t)$ denotes the row gradient at the observed configuration.
Thus the conditional mean derivative of each increment has absolute
value at most $2d\Delta(K_{qS,0})$. All other factors in the product
rule are measurable given that history.

The product is absolutely continuous along the segment. Its derivative
is integrable jointly in the randomness and the parameter: each factor
changes by at most $2d$, and all moments at $x$ are finite. Integrate
the conditional bound using Cauchy--Schwarz and $\Delta^2\le\Delta$.
The remaining $m-1$ factors have product norm in $L^2$ at most
$C_m(1+\log L)^{m-1}$ by H\"older and the arbitrary-start estimates
at their respective left endpoints. The shrinking blocks give
\[
 \E\Delta(K_{qS,0})\le(1-c\sqrt\delta)^{\lfloor q/(5\delta)\rfloor}
 \le e^{-c' q(\log L)^2},\qquad \delta=(\log L)^{-4}.
\]
This proves the key estimate. Take $x$ to be the actual configuration
at the cut and $y$ an independent stationary shape, both with minimum
zero. Translation does not affect $G$. Now $\|d\|_2\le C L$ and
$\|X\|_2\le C_n$. Apply the estimate to $\E[X(G(x)-G(y))]$.
Since $q\ge1$, the exponential absorbs $L(1+\log L)^{m-1}$ uniformly,
which proves \eqref{mix}.

\subsection{Summing the cumulants}
Write $r=\max j_i-\min j_i$. For $n\ge2$ we have
\begin{equation}\label{cumb}
 |\kappa(A_{j_1},\ldots,A_{j_n})|\le C_n e^{-c_n r}.
\end{equation}
For $r>0$ split at a largest index gap, of size at least $r/(n-1)$.
This leaves at least $r/(n-1)-1$ unused blocks. The subtraction of
one changes only the prefactor in the exponential bound.
In the joint cumulant polynomial replace each crossing moment by the
product of its two parts. This gives the cumulant of groups on independent
copies, hence zero. Each replacement costs the stated bound by
\eqref{mix}, since all other moments are bounded by \eqref{mom}.
For $r=0$ use \eqref{mom} alone.

Extend the stationary increment sequence to integer indices and put
\[
 c_{n,N}=\sum_{j_2,\ldots,j_n\in\mathbb Z}
 \kappa(A_0,A_{j_2},\ldots,A_{j_n}),\qquad c_{1,N}=\E A_0
\]
where the sum applies for $n\ge2$. At most $(2r+1)^{n-1}$ relative
tuples have span at most $r$. Each tuple occurs $(m-r)_+$ times, so
absolute summability even with a span factor gives
\begin{equation}\label{cumlinear}
 \kappa_n\left(\sum_{j=0}^{m-1}A_j\right)=m c_{n,N}+O_n(1).
\end{equation}
At each fixed finite set of endpoints, the median minus $B$ tends
to the same constant in probability by stationary readiness from
Section \ref{marked}, which uses both Proposition \ref{bulk} and \eqref{convert}.
Thus Theorem \ref{joint} gives convergence of the increments to those
of $Y$, with convergence of moments by \eqref{mom}. Only the tuple
with all indices zero survives by independence. Dominated convergence
and the Poisson exponent give
\[
 c_{1,N}\to v_*,\qquad c_{n,N}\to
 \pi^2\int_0^\infty \log^n(1+r)\frac{\dd r}{r^2}
 =\pi^2 n!\,\zeta(n)\quad(n\ge2).
\]
Indeed integration by parts and $y=\log(1+r)$ give the integral
$n\int_0^\infty y^{n-1}/(e^y-1)\,\dd y$ before the factor $\pi^2$.
Expand the denominator's reciprocal as $\sum_{k\ge1}e^{-ky}$ and
integrate the nonnegative terms.

\paragraph{From stationary blocks to ranks.}
Here we fix $N$. Constants can depend on $N$ and the deterministic
initial configuration. Write $h=S$ and $a=\mu$ for large $N$.
For small $N$ use $h=2$, $a=0$ and the maximum instead of $B$.
Write $H$ for this choice of coordinate in the laboratory frame.
Set $A_j=H((j+1)h)-H(jh)-ah$. At $u=mh+r$, $0\le r<h$,
each laboratory rank $R$ satisfies
\[
 R(u)-au=H(0)+\sum_{j<m} A_j+D_m(r),\qquad
 D_m(r)=R(u)-H(mh)-ar.
\]
Give the last variable index $m$, even when $r=0$.
All these increments have moments of every order uniformly in the
index and in $r$. Indeed $H$ lies between the extreme ranks up to
a fixed additive constant by monotonicity and translation covariance.
The starting diameter and the largest absolute displacement in the
free forest over $h$ therefore bound the increments up to constants.
The latter maximum has a Gaussian tail by counting terminal descendants
whose ancestral paths cross a level, and applying Brownian reflection.
The fixed-$N$ diameter estimate controls the former.

To compare two groups of variables, cut at the end of the earlier
group's last block. Draw an independent shape with the same law as
the shape at the cut. Drive both futures by the same fresh forests.
The second future is independent of the earlier group. If the gap
before the later group contains $q$ disjoint two-unit trials, the
probability that the shapes still differ is at most $(1-p_N)^q$,
where $p_N>0$ is the probability of the common reset event.
Once the shapes agree, all later increments agree by translation
invariance. For products $U,V$ of the earlier and later variables,
write $V'$ for the second copy. Then
\[
 |\E(UV)-\E U\E V|\le
 \|U\|_4\|V-V'\|_4(1-p_N)^{q/2}.
\]
This proves the fixed-$N$ version of \eqref{mix} without conditioning
any moments on a reset. It gives the span bound \eqref{cumb} also
for the terminal variable and for deterministic starts.

Instead start the second copy at time zero in stationarity. The same
estimate compares moments with least index $j$ to stationary moments
with error $C_{N,n}e^{-c_Nj}$. The polynomial formula gives the same
bound for cumulants. Taking the geometric mean with the span bound
gives a summable error: for least index $j$ and span $d$ there are
at most $(1+d)^n$ ordered tuples. Terms containing $D_m(r)$ have
one index fixed and hence sum to $O_{N,n}(1)$ by the span bound
alone. For order one use the bounded first moment of $D_m(r)$.
Thus the physical rates are $a+c_{1,N}/h$ and $c_{n,N}/h$ for $n\ge2$,
with stationary coefficients defined using the chosen block length.
The same summation proves their existence for small $N$.
The fourth centered moment is $O_N(1+u^2)$ by the second and fourth
cumulant bounds. Markov's inequality and Borel--Cantelli give the
almost sure speed at integer times. The diameter and free forest
bounds over unit intervals give the same speed at all times.

Finally suppose $m=m_N\to\infty$ under stationarity. For partial
sums of $A_j-c_{1,N}$ divided by $\sqrt m$ on the grid $j/m$,
\eqref{cumb} bounds cumulants of order $n\ge3$ of each fixed linear
combination by $O_n(m^{1-n/2})$, with constants depending on the
combination. The covariance of two disjoint consecutive sums is
$O(1)$ before normalization by summable span, and \eqref{cumlinear}
gives the variances. The method of moments gives Brownian
finite-dimensional limits with variance rate $\pi^4/3$. The fourth
moment of any centered sum of $b\ge1$ consecutive increments is at
most $C b^2$ by \eqref{cumlinear}. Linear interpolation thus has
fourth increment moment at most $C|t-s|^2$ (inside one mesh interval
use linearity, then split at its endpoints). Kolmogorov's criterion
gives tightness on compact intervals. Actual within-block fluctuations
of $B$ after centering have the same limit, since the maximum over
$O(m)$ blocks divided by $\sqrt m$ tends to zero in probability by
\eqref{mom} with $p>2$. At any fixed collection of times, a median
in place of $B$ costs $O_{\Prob}(1)$ before division, by
Proposition \ref{bulk} in stationarity. This proves the last assertion
of Theorem \ref{transport}.

\section{The tree at an atypical speed}\label{conditioned}

Brunet and Derrida \cite{bias} derived a family of coalescents by
biasing speed in a solvable model and predicted its appearance much
more widely. In the Brownian system we can condition directly on an
observed displacement window. Write
\[
 \Pi(\dd y)=\pi^2\frac{e^y}{(e^y-1)^2}\dd y,\qquad
 K(\theta)=v_*\theta+
 \int_0^\infty(e^{\theta y}-1-\theta y)\Pi(\dd y),\quad\theta<1 .
\]
Here $\Pi$ is the image of the jump intensity per unit time in
\eqref{jump}.

\begin{theorem}\label{speedcond}
Fix any $a\in\R$ and bounded interval $I$ of positive length.
Let $\theta<1$ solve $K'(\theta)=a$.
In the joint regime of Theorem \ref{joint} condition on
$M_N(T)-aT\in I$. Take $N\to\infty$ first, then $T\to\infty$.
At fixed backward times from $T$ the sample genealogy converges
to the coalescent in which a specified set of $j\ge2$ out of $b$
blocks merges at rate
\[
 \pi^2\int_0^1 p^{j-2}(1-p)^{b-j-\theta}\dd p .
\]
The probability of the conditioning event satisfies
\[
 \lim_{N\to\infty}\Prob\{M_N(T)-aT\in I\}
 \ \sim\
 \frac{e^{-T(\theta a-K(\theta))}}{\sqrt{2\pi T K''(\theta)}}
 \int_I e^{-\theta x}\dd x\qquad (T\to\infty).
\]
\end{theorem}

\begin{proof}
We first take the population limit. Write $Y$ for the limiting
displacement. Its law at each positive time has a continuous density,
as we show below. Thus neither endpoint of the conditioning interval
has positive mass. Theorem~\ref{joint} gives convergence of the
numerator for every prescribed partition history at finitely many
times, and of the denominator. The density estimate below gives a
positive limiting denominator for every $T>0$.

We now work entirely in the limiting experiment. The compensated
Poisson formula gives $\log\E e^{sY_t}=tK(s)$ for $s<1$.
Indeed, first keep only jumps above $\epsilon$ and compensate them.
The discarded centered part has variance $t\int_0^\epsilon y^2\Pi(\dd y)\to0$.
Choose $q>1$ with $qs<1$. The truncated formula at $qs$ bounds
the $q$th moments of the exponentials uniformly, since the integrand
in $K(qs)$ is nonnegative and integrable. This justifies the limit.
In particular $K''(s)=\int y^2e^{sy}\Pi(\dd y)>0$.
The density of $\Pi$ is asymptotic to $\pi^2/y^2$ at zero and to
$\pi^2e^{-y}$ at infinity. Hence $K'(s)-K'(0)=
\int y(e^{sy}-1)\Pi(\dd y)$ tends to $-\infty$ and $+\infty$
at the two ends of its domain, by monotone convergence. This proves
existence and uniqueness of $\theta$.

Change measure on $[0,T]$ by $\exp\{\theta Y_T-TK(\theta)\}$.
Under this measure the increments remain independent. Subtraction
of the two cumulant exponents replaces $\Pi(\dd y)$ by
$e^{\theta y}\Pi(\dd y)$ and gives mean rate $a$. To see the change
of jump law directly, take any finite collection of disjoint time
and height rectangles bounded away from height zero. The exponential
weight factors over their independent Poisson restrictions and the
complement. On a rectangle $D$, the normalized factor is
\[
 \prod_{(t,y)\in D}e^{\theta y}
 \exp\left\{-\int_D(e^{\theta y}-1)\dd t\,\Pi(\dd y)\right\},
\]
where the product runs over its points. Multiplication of the Poisson
series gives the new intensity on each rectangle. These restrictions
determine the jump process. The change of
measure depends only on the path, so it leaves the conditional law
of all marks unchanged.

Let $f_t$ denote the new density of $Y_t-at$ and set
$\sigma^2=K''(\theta)$. We claim that
\[
 \sup_x\left|\sqrt t f_t(x)-
 \frac{e^{-x^2/(2t\sigma^2)}}{\sqrt{2\pi\sigma^2}}\right|\to0.
\]
Indeed the negative logarithm of the modulus of the characteristic
function at frequency $u$ is
$t\int(1-\cos(uy))e^{\theta y}\Pi(\dd y)$.
Integrate over $0<y<(1+|u|)^{-1}$ and use
$1-\cos(uy)\ge c u^2y^2$ there. The result is at least
$ctu^2/(1+|u|)$. This proves integrability for every $t>0$,
also at zero tilt. In fact the exponential decay at infinity gives
a density analytic on the real line by Fourier inversion in a strip.
It cannot vanish throughout any open interval because its integral is one.
At frequency $u/\sqrt t$ the characteristic
functions converge to $e^{-\sigma^2u^2/2}$ by the second moment
expansion. For $t\ge1$ they are bounded by
$\exp\{-cu^2/(1+|u|)\}$. Fourier inversion and dominated convergence
prove the claim uniformly in $x$.

Undoing the tilt gives the limiting event probability as
\[
 e^{-T(\theta a-K(\theta))}\int_I e^{-\theta x}f_T(x)\dd x.
\]
This proves the stated equivalent. Fix $h$ larger than all requested
backward times. Put $Z=Y_T-Y_{T-h}-ah$. Relative to the tilted law
of the last $h$ units and their marks, the original conditional law
has density
\[
 \frac{\int_I e^{-\theta x} f_{T-h}(x-Z)\dd x}
      {\int_I e^{-\theta x} f_T(x)\dd x}.
\]
This follows by integrating out the independent initial increment.
The ratio tends to one for each fixed $Z$ and is uniformly bounded
for large $T$. The tilted law of this segment does not depend on $T$
after translation. Thus convergence holds in total variation.

Finally, a jump of size $y$ selects each block with probability
$p=1-e^{-y}$. In this variable the tilted intensity per unit time
is $\pi^2 p^{-2}(1-p)^{-\theta}\dd p$. Multiplication by
$p^j(1-p)^{b-j}$ gives the stated rate. It is integrable since
$j\ge2$ and $\theta<1$. Thus only finitely many effective mergers
occur on a bounded interval for a fixed sample.
\end{proof}

In units of the mean pair time this is a probability measure
$(1-\theta)(1-p)^{-\theta}\dd p$ for the $\Lambda$-coalescent.
It ranges from the binary coalescent in the limit $\theta\to-\infty$
to a single star merger in the limit $\theta\uparrow1$, by weak
convergence of these measures to point masses at zero and one
respectively. The unbiased case has $\theta=0$. This statement uses
the large-population limit first. The unconditional transport theorem
uses the opposite order.

\section{Further remarks}
The limiting front determines the probability of a merger. A jump
of size $y$ uses a Bernoulli parameter $1-e^{-y}$.
Theorem \ref{posterior} concerns a fixed number of deterministic
partition times and uniformly sampled ranks, averaged over those
ranks. It gives neither a uniform claim for specially chosen tuples
of ranks nor total variation convergence for exact merger times.
At fixed $N$, the full record includes a finite list of possible
merger times. The limiting process may also merge several blocks at
once whereas a finite system has binary splits.
The constant $\pi^2$ in the clock uses the
splitting rate in Section 1. For standard Brownian motion with binary
splitting at rate one, use the rate-$1/2$ process at time $2u$ and
divide positions by $\sqrt2$. The genealogical clock doubles and
the leading variance rate is unchanged.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the literature search, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.


\begin{thebibliography}{99}

\bibitem{stonegene}
B. Stone. Actual hard-selection branching Brownian genealogy:
direct continuum transfer and exponential-tail mechanism.
GitHub, \texttt{blakestone-x/math}, commit \texttt{d93bb8dc5cab}, 22 December 2026.
\bibitem{stonefront}
Blake Stone repository (byline: Research review addendum).
Stationary fluctuation means and static shape offsets for actual
hard-selection branching Brownian motion.
GitHub, \texttt{blakestone-x/math}, commit \texttt{704ef3198a7d}, 22 December 2026.
\bibitem{stonespeed}
Blake Stone research program. Exact third-order speed of the actual
$N$-branching Brownian motion: a population-slack skeleton sandwich.
GitHub, \texttt{blakestone-x/math}, commit \texttt{fab6d2ec2009}, 22 December 2026.
\bibitem{pengwu}
Q. Peng and P. Wu. The Bolthausen--Sznitman coalescent in exact-size
Brunet--Derrida systems. Zenodo, 26 December 2026,
doi:10.5281/zenodo.25663445. See also version 2.3.0,
doi:10.5281/zenodo.25673099.
\bibitem{wupeng}
P. Wu and Q. Peng. Long-time cumulants of the stochastic logistic
Fisher--KPP front. Zenodo, version 1.1.0, 2026,
doi:10.5281/zenodo.25666489.

\bibitem{bdphys}
E. Brunet, B. Derrida, A. H. Mueller and S. Munier.
A phenomenological theory giving the full statistics of the position
of fluctuating pulled fronts. \emph{Phys.\ Rev.\ E} \textbf{73}
(2006), 056126. \href{https://doi.org/10.1103/PhysRevE.73.056126}{doi:10.1103/PhysRevE.73.056126}.
\bibitem{bdgene}
E. Brunet, B. Derrida, A. H. Mueller and S. Munier.
Effect of selection on ancestry: an exactly soluble case and its
phenomenological generalization. \emph{Phys.\ Rev.\ E} \textbf{76}
(2007), 041104. \href{https://arxiv.org/abs/0704.3389v1}{arXiv:0704.3389v1}.
\bibitem{surv}
J. Berestycki, N. Berestycki and J. Schweinsberg.
Survival of near-critical branching Brownian motion.
\emph{J. Stat. Phys.} \textbf{143} (2011), 833--854.
\href{https://arxiv.org/abs/1009.0406}{arXiv:1009.0406}.
\bibitem{bbs}
J. Berestycki, N. Berestycki and J. Schweinsberg.
The genealogy of branching Brownian motion with absorption.
\emph{Ann. Probab.} \textbf{41} (2013), 527--618.
\href{https://arxiv.org/abs/1001.2337}{arXiv:1001.2337}.
\bibitem{maillard}
P. Maillard. Speed and fluctuations of $N$-particle branching
Brownian motion with spatial selection. \emph{Probab. Theory
Related Fields} \textbf{166} (2016), 1061--1173.
\href{https://arxiv.org/abs/1304.0562}{arXiv:1304.0562}.
\bibitem{stonetail}
B. Stone. Companion source file \texttt{N-BBM-Forward-FV-and-Tail-Review-1652.tex},
opening section \href{https://github.com/blakestone-x/math/blob/d93bb8dc5cabc08f9332d90fed86830304749abf/science/computational-time/manuscripts/actual-NBBM-genealogy-1724/N-BBM-Forward-FV-and-Tail-Review-1652.tex}{``Forward finite-palette generator and true genealogies.''}
GitHub, \texttt{blakestone-x/math}, commit \texttt{d93bb8dc5cab}.
\bibitem{bt}
J. Berestycki and O. Tough. Selection principle for the $N$-BBM.
\href{https://arxiv.org/abs/2407.05792v1}{arXiv:2407.05792v1} (2024).
\bibitem{stonestart}
Blake Stone research program. \href{https://github.com/blakestone-x/math/blob/d93bb8dc5cabc08f9332d90fed86830304749abf/science/computational-time/manuscripts/actual-NBBM-good-startup-fluctuations-1745/Actual-N-BBM-Good-Startup-Fluctuations.tex}{Finite-time fluctuations of actual hard-selection BBM from arbitrary broad Good configurations}.
GitHub, \texttt{blakestone-x/math}, commit \texttt{d93bb8dc5cab}, 22 December 2026.
\bibitem{bias}
E. Brunet and B. Derrida.
How genealogies are affected by the speed of evolution.
\emph{Philos.\ Mag.} \textbf{92} (2012), 255--271.
\href{https://doi.org/10.1080/14786435.2011.620028}{doi:10.1080/14786435.2011.620028}.
\bibitem{blg} J. Bertoin and J.-F. Le Gall. The Bolthausen--Sznitman coalescent and the genealogy of continuous-state branching processes. Probab. Theory Related Fields 117 (2000), 249--266. DOI: 10.1007/s004400050006.
\bibitem{bg} J. B\'erard and J.-B. Gou\'er\'e. Brunet--Derrida behavior of branching-selection particle systems on the line. Commun. Math. Phys. 298 (2010), 323--342. DOI: 10.1007/s00220-010-1067-y.
\bibitem{gs} P. Groisman and N. Soprano-Loto.
Rank Dependent Branching-Selection Particle Systems.
\href{https://arxiv.org/abs/2008.09460v2}{arXiv:2008.09460v2} (2020).
\end{thebibliography}
\end{document}